\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,booktabs,longtable,array,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\spanQ}{span_{\mathbb Q}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\one}{\mathbf 1}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\title[Universal rationalization and common integer realizations]{Universal Rationalization and Integral Common Realizability of Entropy-Optimal Secret Sharing}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{December 31, 2026}
\thanks{\copyright\ 2026 Chunqing Liu and Chuyu Liu. This work is licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0).}
\hypersetup{pdftitle={Universal Rationalization and Integral Common Realizability of Entropy-Optimal Secret Sharing},pdfauthor={Chunqing Liu; Chuyu Liu},pdfsubject={Rational density under simultaneous closed entropy constraints},pdflang={en}}
\begin{document}
\begin{abstract}
Let a rational polyhedron carry finitely many rational affine maps to probability simplices. We prove that rational points are dense in the region on which all the Shannon entropies are bounded above by logarithms of positive rational numbers. The same conclusion holds for positive algebraic parameters. Approximation preserves every rational affine identity of the original point, its polyhedral face, and all marginal supports. The proof uses OpenAI's differential independence theorem to construct one direction that decreases every moving tight entropy; rational cancellation equations treat the remaining boundary constraints. We also characterize the boundary cancellation tensor by algebraicity and establish a finite rational contact decomposition.

Applied to Yeo's compatible witness tables, the theorem proves that real feasibility, rational feasibility and one common integer row population are equivalent, both for a prescribed table and when the table may vary. We derive incidence identities and an exact criterion for replacing correlated witnesses by independent ones while retaining their decoders and conditional supports. At secret order $36$ we give an optimal four-left, three-right construction and prove a strict entropy cost for extending its prescribed joint law, even with additional randomness. Sharp mixture examples and two genuine correlation counterexamples delineate these results. Unrestricted four-left, four-right feasibility at order $36$ remains open.
\end{abstract}
\maketitle

\section{Introduction}
An entropy bound and a bound on alphabet size impose different requirements on a finite probability law. A law on many symbols may have small entropy, and a law on a finite set may have irrational probabilities. Even when all recovery and privacy conditions reduce to rational linear equations, imposing several closed entropy inequalities creates an additional arithmetic question. Rational points are dense in a rational polyhedron, but this fact alone does not keep a point on the permitted side of several tight entropy boundaries.

We resolve this question for a finite family of affine marginals of one common law. All logarithms are natural, and $0\log0=0$. For a finite nonempty set $B$, write $\Delta(B)$ for its probability simplex and
\[
 H(r)=-\sum_{b\in B:r_b>0}r_b\log r_b.
\]
A rational affine map is the restriction of an affine map whose coefficients are rational.

\begin{theorem}[Simultaneous rational density]\label{thm:density}
Let $P\subseteq\R^N$ be defined by finitely many rational affine equations and weak inequalities. Let $I$ be finite and let $r_i:P\to\Delta(B_i)$ be rational affine maps. For positive algebraic numbers $M_i$, put
\[
 E=\{p\in P:H(r_i(p))\le\log M_i\text{ for every }i\in I\}.
\]
Then
\begin{equation}\label{eq:density}
 \overline{E\cap\Q^N}=E.
\end{equation}
More precisely, every $p\in E$ has rational feasible approximants satisfying every rational affine equation true at $p$, lying in the relative interior of the same face of $P$, and having exactly the same marginal supports. Each initially rational marginal is fixed entrywise. Every marginal with an irrational entry at $p$ satisfies its entropy bound strictly at the approximants.
\end{theorem}

In particular the theorem holds for the positive rational parameters in the title problem. It includes feasible sets with no point satisfying all the entropy bounds strictly. The coordinates of $p$ need not be probabilities, and $P$ need not be bounded. The finiteness of the family and of the marginal alphabets is essential to the argument.

The arithmetic input is the differential independence theorem in OpenAI's work on Schanuel's conjecture~\cite[Theorem~1.5]{OAI}. We state its precise form in Theorem~\ref{thm:external}. From it we construct a common direction whose first-order entropy gaps are sums of squares. A rational affine slice then handles constraints with zero first-order variation. The proof uses no conjectural transcendence statement. An alternative argument through a transcendence-degree deficit is given in Appendix~\ref{app:deficit}.

For a single tight marginal the relevant arithmetic object is
\begin{equation}\label{eq:tensor-intro}
 \mathcal D_M(r)=\sum_{b:r_b>0}r_b\otimes_{\Q}\log(Mr_b)
 \quad\in\R\otimes_{\Q}\R.
\end{equation}
At $H(r)=\log M$ with $M$ positive algebraic, this tensor vanishes exactly when all the entries of $r$ are algebraic. Baker's linear independence theorem gives one implication; a second logarithmic derivative and positivity give the converse. Before using differential independence, we prove an elementary rational-slice theorem: vanishing at all tight marginals except any one designated marginal already suffices for rational approximation. This explains the obstruction that the common direction removes.

\subsection{Secret sharing and common integer counts}
Consider a tree with $c$ vertices, replace each vertex by a complete multipartite module, and attach a private witness to every module. Pairs joined by an edge recover the secret; every independent coalition must be jointly independent of it. For a uniform secret on $q=t^c$ values, attaining the unrestricted entropy ratio $2-1/c$ means that every share has entropy at most $\log M$, where $M=t^{2c-1}$. Attainment at a prescribed $q$ is a separate existence question. The underlying core bound is due to Csirmaz and Tardos~\cite{CT}; the equality structure, finite attainment and compatible-table reduction are due to Yeo~\cite{YF,YT,YG}.

Yeo's Theorem~6.5 gives finite decoder data, three compatibility tests, and a rational polytope $P_{\mathcal T}$ of joint row weights. The witnesses are marginals of that same vector. His question in \cite[\S12]{YG} asks whether real weights can always be replaced by rational ones. Theorem~\ref{thm:density} proves this for each prescribed compatible table, with every positive row retained. Existential quantification over tables then gives the version allowing a different table as well. Section~\ref{sec:tables} includes the full argument connecting the three tests to all private coalitions.

Equivalently there is one vector of nonnegative integers $(n_y)_{y\in\Omega}$, with $D=\sum_y n_y>0$, satisfying the homogeneous balance equations and, for every witness $i$,
\begin{equation}\label{eq:integer-intro}
 D^D\le M^D\prod_{b:N_{ib}>0}N_{ib}^{N_{ib}},
 \qquad N_{ib}=\sum_{y:y_i=b}n_y.
\end{equation}
The entropy comparison for a rational histogram already appears in Yeo's criterion. The new conclusion is the existence of a \emph{common} integer population from simultaneous real feasibility. Choosing an integer histogram separately for each witness does not ensure this conclusion.

\subsection{The joint structure beyond rationalization}
For two modules, $q=t^2$ and $M=t^3$, core equality yields integers $m_s(u,v)$ on every pair of witness symbols, including pairs with zero original probability. They are independent of the chosen representatives. On the original support every $m_s(u,v)$ equals one. We prove that witnesses can be made independent, with their marginal laws, own decoders and conditional label supports retained, exactly when this equality holds on the whole product alphabet. Weighted deviations have zero margins and lie on cycles of the missing-pair graph. In particular a forest of missing pairs causes no obstruction. If $\Gamma$ is the set on which all these integers are one, then
\[
 -\log(\mu\otimes\nu)(\Gamma)\le I(U;V)\le\log t.
\]
This graph concerns witness pairs; it is different from the access-structure forest in Yeo's classification.

At $q=36$ we construct an optimal four-left, three-right law from a base difference array credited to Abel in Colbourn and Dinitz~\cite{CD}, together with compatible paired partitions. All $432$ cross-cell bijections are reduced to explicit binary and ternary checks. Retaining this entire joint law imposes a strict extension obstruction: an added right share $T$, with arbitrary fresh randomness, satisfies
\[
 \Pr(T=\tau)\le\frac5{1296},\qquad
 H(T)\ge\log216+\log(6/5)+\frac{\log5}{1296}.
\]
An explicit extension has entropy $\log432$. The separation extends to $t=6m$ for every positive odd $m$. It is an obstruction to extending prescribed data. It does not settle the existence of a completely redesigned four-left, four-right law.

\subsection{Relation to earlier work and organization}
Rational approximation of entropy vectors is used in information theory and database theory~\cite{AKNS}. Entropy minimization over polytopes also makes use of rational vertices~\cite{KSS}. These approximations or one-objective statements do not preserve an arbitrary finite family of closed entropy caps on the same affine law. Blakaj and Wolf~\cite{BW} apply Baker's theorem to entropy values and study entropy level sets; our tensor criterion records the rational equations at a particular boundary law. Our application concerns exact fixed secret size and exact entropy caps.

Orthogonal arrays, difference matrices and mutually orthogonal Latin squares provide necessary local data and useful masks~\cite{PZ,CD,ACW}. Cross-module compatibility imposes further conditions on the same witnesses. A similar order of quantifiers occurs in arithmetic tensor geometry: one matching must satisfy all the local integral conditions~\cite{AT0}. Here the common object is a finite joint probability law, or its integer row counts. We make no identification between these mathematical objects.

Sections~\ref{sec:arithmetic} and \ref{sec:geometry} prove rational density and its geometric consequences. Sections~\ref{sec:tables} and \ref{sec:incidence} establish the secret-sharing and witness-structure applications. Sections~\ref{sec:joint}--\ref{sec:forced} give the genuine constructions and sharpness results. The appendices contain the longer constructions, a second arithmetic proof and the precisely scoped finite exclusions. The open questions in Section~\ref{sec:open} concern existence and extension after the arithmetic issue has been settled.

\section{Arithmetic of simultaneous entropy boundaries}\label{sec:arithmetic}

\subsection{Rational affine spaces and an exact entropy identity}
For $p\in\R^N$ let $W_p$ be the common zero set of all rational affine forms that vanish at $p$, and let $V_p$ be its direction space. The coefficient vectors of those forms span a finite-dimensional rational vector space, so a finite list defines $W_p$. Rational Gaussian elimination gives a rational base point and a rational basis for $V_p$. Thus $W_p\cap\Q^N$ is dense in $W_p$, and
\[
 \dim W_p=\dim_{\Q}\spanQ(1,p_1,\ldots,p_N)-1.
\]
If $p\in P$, every active defining inequality of $P$ stays at equality on $W_p$. Every zero coordinate of a rational affine probability map stays zero there. In a sufficiently small relative neighborhood of $p$, all remaining defining inequalities and all positive marginal coordinates retain their signs. This gives a neighborhood contained in the relative interior of the same face, with unchanged marginal supports. We will always work inside such a neighborhood.

For probability vectors $w,r$ with $\supp w\subseteq\supp r$, put
\[
 \KL(w\Vert r)=\sum_{b:w_b>0}w_b\log\frac{w_b}{r_b}.
\]
The inequality $\log x\le x-1$ gives $\KL(w\Vert r)\ge0$, with equality exactly when $w=r$. Direct expansion gives, for every $M>0$,
\begin{equation}\label{eq:kl}
 \log M-H(w)=\KL(w\Vert r)+\sum_{b:r_b>0}w_b\log(Mr_b).
\end{equation}
The formula remains valid if some positive coordinates of $r$ disappear in $w$.

\subsection{The cancellation tensor and one exceptional marginal}
Fix a finite probability vector $r$ and $M>0$. On $B^+=\supp r$ write $\ell_b=\log(Mr_b)$ and define $\mathcal D_M(r)$ by \eqref{eq:tensor-intro}. In all sums involving logarithms or division by a probability below, $b$ ranges only over the positive support of the reference marginal. Zero bins are omitted before any differentiation.

\begin{lemma}\label{lem:tensor}
Choose a rational basis $\lambda_1,\ldots,\lambda_n$ for the span of the $\ell_b$, and write $\ell_b=\sum_k v_{bk}\lambda_k$ with $v_{bk}\in\Q$. Then
\begin{equation}\label{eq:cancellation}
 \mathcal D_M(r)=0\quad\Longleftrightarrow\quad
 \sum_b r_bv_{bk}=0\quad(1\le k\le n).
\end{equation}
Equivalently, there is a finite rational matrix $V$ with $\ell$ in its real column span and $r^{\mathsf T}V=0$. In this case every rational-linear map $A:\R\to\R$ satisfies $\sum_b A(r_b)\ell_b=0$.
\end{lemma}
\begin{proof}
Apply coordinate functionals on the rational span of the $\lambda_k$ to the second tensor factor. They isolate the coefficients in \eqref{eq:cancellation}; their extensions to $\R$ show necessity. Bilinearity gives sufficiency. For the last assertion apply $A$ to each rational equation and recombine with the $\lambda_k$. The empty basis is allowed.
\end{proof}

For $p\in E$ set $s_{ib}=r_i(p)_b$ and, on its positive bins, $\ell_{ib}=\log(M_i s_{ib})$. Define the affine comparison forms
\begin{equation}\label{eq:comparison}
 C_i(z)=\sum_{b:s_{ib}>0}r_i(z)_b\ell_{ib}.
\end{equation}
Thus $C_i(p)=\log M_i-H(r_i(p))$. At a tight index with zero tensor, Lemma~\ref{lem:tensor} gives rational affine equations true at $p$; they hold throughout $W_p$. Consequently
\begin{equation}\label{eq:fixed-comparison}
 C_i|_{W_p}=0\qquad\text{at every tight zero-tensor index.}
\end{equation}

\begin{theorem}[One exceptional marginal]\label{thm:one-exception}
Suppose $p\in E$ and the tensors vanish at all tight indices except possibly one designated index $i_0$. Then $p$ has rational feasible approximants in $W_p$, in the same face and with the same marginal supports. This assertion requires no arithmetic hypothesis on the positive parameters $M_i$.
\end{theorem}
\begin{proof}
Covered tight indices satisfy \eqref{eq:fixed-comparison}; slack indices have $C_i(p)>0$. If $i_0$ is tight and $C_{i_0}$ is nonconstant on $W_p$, move arbitrarily slightly into its positive open half-space. If it is constant, it vanishes there. If it is slack, no displacement is needed. A sufficiently close rational point of $W_p$ preserves all these finitely many strict inequalities as well as the required signs. Formula~\eqref{eq:kl} proves every cap.
\end{proof}

If the designated marginal is initially slack, one may compare it with its current entropy instead of its cap. The same proof gives $H(r_{i_0}(u))\le H(r_{i_0}(p))$ for the approximants. A rational tight marginal has tensor $1\otimes(\log M-H(r))=0$. We therefore obtain the following criterion, including its closure assertion.

\begin{corollary}\label{cor:tensor-existence}
For a fixed rational affine entropy system and $J\subseteq I$ with $|J|\le1$, let $E_J$ consist of the feasible points passing every tight tensor test outside $J$. Then
\[
 E\cap\Q^N\subseteq E_{\varnothing}\subseteq E_J
       \subseteq\overline{E\cap\Q^N}.
\]
These sets have the same closure, and nonemptiness of any one is equivalent to rational feasibility. In particular any one test may be designated as the exception. The existence equivalences apply both on a fixed compatible table and after existential quantification over tables.
\end{corollary}

\subsection{The external arithmetic input}
A field derivation over $\Q$ is an additive map satisfying the product rule and vanishing on $\Q$. It need not be continuous.

\begin{theorem}[OpenAI, differential independence~\cite{OAI}]\label{thm:external}
For every additive map $F:\C\to\C$ there exists a derivation $\partial\in\operatorname{Der}_{\Q}(\C,\C)$ such that
\begin{equation}\label{eq:external}
 \partial z-\frac{\partial(e^z)}{e^z}=F(z)
 \qquad(z\in\C).
\end{equation}
\end{theorem}
The quantifier provides one derivation for all arguments. To obtain the real form, take an additive $f:\R\to\R$ and set $F(z)=f(\operatorname{Re}z)$. For real $x$ put $Dx=\operatorname{Re}(\partial x)$. Taking real parts in the product rule for real scalars shows that $D$ is a real field derivation. Evaluating \eqref{eq:external} at $\log a$, for $a>0$, gives
\begin{equation}\label{eq:real-discrepancy}
 D(\log a)=\frac{Da}{a}+f(\log a).
\end{equation}
No analytic chain rule for an arbitrary derivation is asserted.

Every derivation kills each algebraic number: applying it to a minimal polynomial gives $m'(a)Da=0$, and $m'(a)\ne0$ in characteristic zero. Suppose now that $M_i$ is algebraic and $i$ is tight at $p$. Apply $D$ from \eqref{eq:real-discrepancy} to $\sum_b s_{ib}\ell_{ib}=0$. Since $DM_i=0$ and $\sum_b Ds_{ib}=0$, the product rule yields
\begin{equation}\label{eq:tight-rule}
 \sum_b (Ds_{ib})\ell_{ib}=-\sum_b s_{ib} f(\ell_{ib}).
\end{equation}

For any real field derivation $A$, define an additive map
\[
 g_A(x)=A\left(\frac{A(e^x)}{e^x}\right).
\]
Additivity follows by applying the product rule to $e^{x+y}=e^xe^y$ twice. At a probability vector $s$ and algebraic $M>0$,
\begin{equation}\label{eq:squares}
 \sum_{b:s_b>0}s_b g_A(\log(Ms_b))
 =\sum_b A^2s_b-\sum_b\frac{(As_b)^2}{s_b}
 =-\sum_b\frac{(As_b)^2}{s_b}.
\end{equation}

\begin{lemma}[One common direction]\label{lem:common-direction}
At $p\in E$ there is a real field derivation $\delta$ for which
\begin{equation}\label{eq:common-direction}
 \sum_b(\delta s_{ib})\ell_{ib}\ge0
\end{equation}
at every tight index, with strict inequality whenever its tensor is nonzero. If the tensor is zero, \eqref{eq:fixed-comparison} holds independently of this choice.
\end{lemma}
\begin{proof}
Choose a common rational basis $\lambda_1,\ldots,\lambda_n$ for all tight logarithms and write $\ell_{ib}=\sum_k v_{ibk}\lambda_k$. Set $a_{ik}=\sum_b s_{ib}v_{ibk}$. For each nonzero tensor the polynomial $P_i(X)=\sum_k a_{ik}X^{k-1}$ is nonzero by Lemma~\ref{lem:tensor}. Choose a rational number $a$ outside the roots of these finitely many polynomials. Prescribe $f(\lambda_k)=a^{k-1}$ and extend rational-linearly to $\R$.

The real discrepancy rule gives a derivation $A$ such that \eqref{eq:tight-rule} has right side $-P_i(a)$. Thus $A$ moves at least one positive entry of every nonzero-tensor tight marginal. Apply the real discrepancy rule a second time, now to the single additive map $g_A$, and call its derivation $\delta$. Equations~\eqref{eq:tight-rule} and \eqref{eq:squares} give
\[
 \sum_b(\delta s_{ib})\ell_{ib}
   =\sum_b\frac{(As_{ib})^2}{s_{ib}}.
\]
This has exactly the required signs. If there are no nonzero tight tensors, take $\delta=0$.
\end{proof}

\subsection{Proof of simultaneous rational density}
\begin{proof}[Proof of Theorem~\ref{thm:density}]
Fix $p\in E$ and a tolerance $\varepsilon>0$. Use the comparison forms \eqref{eq:comparison}, the rational affine space $W_p$, and the derivation of Lemma~\ref{lem:common-direction}. Put $v=(\delta p_1,\ldots,\delta p_N)$. For every rational affine form $L$,
\[
 L(p+\tau v)=L(p)+\tau\delta(L(p)).
\]
Thus $v\in V_p$. At each tight nonzero-tensor index the affine form $C_i$ increases strictly in the direction $v$. At every other tight index it is identically zero on $W_p$. Originally slack comparison forms stay positive for a sufficiently small positive $\tau$.

Choose such a $\tau$ so that $p'=p+\tau v$ lies in the sign-preserving neighborhood described above and $\|p'-p\|<\varepsilon/2$. If $v=0$ take $p'=p$. Choose $u\in W_p\cap\Q^N$ close enough to $p'$ that the strict comparison inequalities and all required positive signs persist and $\|u-p'\|<\varepsilon/2$. Formula~\eqref{eq:kl} gives $u\in E$.

Every rational affine equation true at $p$ holds at $u$ by the definition of $W_p$. This includes the active constraints and all zero marginal entries. The choice of neighborhood retains every positive marginal entry and the relative interior of the same face. If $r_i(p)$ is rational, each equation $r_i(z)_b=r_i(p)_b$ is rational affine, so this marginal remains fixed. If $r_i(p)$ has an irrational entry, the rational vector $r_i(u)$ differs from it, and strict positivity of the KL term in \eqref{eq:kl} gives a strict cap. Finally $E$ is closed by continuity and the weak definition of $P$, so the pointwise approximation proves \eqref{eq:density}.
\end{proof}

\subsection{Algebraicity of a boundary tensor and another common direction}
\begin{theorem}\label{thm:algebraic}
Suppose $M>0$ is algebraic and $H(r)=\log M$. The following are equivalent: $\mathcal D_M(r)=0$; every real field derivation over $\Q$ kills every entry of $r$; every entry of $r$ is algebraic over $\Q$.
\end{theorem}
\begin{proof}
If the tensor vanishes, contract its second factor against the rational-linear map $g_A$ for any derivation $A$. Equation~\eqref{eq:squares} gives $\sum_b(Ar_b)^2/r_b=0$, so every $Ar_b=0$.

Conversely, a transcendental entry can be included in a transcendence basis of $\R$ over $\Q$. Partial differentiation in that basis element extends from the rational function field to the algebraic extension $\R$. To see the extension explicitly, if $z$ has minimal polynomial $m$, set $Az=-(Am)(z)/m'(z)$, with $A$ acting on the coefficients. Characteristic zero gives the nonzero denominator and uniqueness. The constructions agree on finite algebraic subextensions and hence on their union. This derivation moves the selected entry. Algebraic elements are killed by every derivation, as already noted.

Finally suppose all entries are algebraic. Choose the basis in Lemma~\ref{lem:tensor} from the logarithms themselves. They are logarithms of positive algebraic numbers. Baker's theorem~\cite{Ba,BaI} says that rational independence of these logarithms implies their linear independence over the algebraic numbers. The tight identity
\[
 0=\sum_k\left(\sum_b r_bv_{bk}\right)\lambda_k
\]
therefore forces every algebraic coefficient to vanish. This gives the tensor equality.
\end{proof}

The first implication can also be proved entirely on the finitely generated field $\Q(M,r_b)$: the multiplicatively additive function $z\mapsto A(Az/z)$ respects every rational logarithmic relation after clearing denominators and exponentiating. Contracting on that finite logarithmic span gives the same sum of squares. This version does not use differential independence.

The arithmetic input gives another proof of the algebraic-to-tensor implication. Apply \eqref{eq:tight-rule} with $f$ successively equal to the coordinate functionals of the logarithmic basis. A derivation kills every algebraic entry, so every coefficient in \eqref{eq:cancellation} vanishes. Thus Baker's classical result provides an independent proof of this boundary statement, but is not needed in the two-discrepancy proof of Theorem~\ref{thm:density}.

Here is the alternative common-direction construction. For each nonzero-tensor tight index $j$, Theorem~\ref{thm:algebraic} supplies a derivation $A_j$ moving one of its entries. Apply \eqref{eq:real-discrepancy} to $f=\sum_j g_{A_j}$. The resulting single derivation satisfies
\[
 \sum_b(\delta s_{ib})\ell_{ib}
 =\sum_j\sum_b\frac{(A_js_{ib})^2}{s_{ib}}
\]
at every tight $i$. The $j=i$ summand is positive whenever required. The rest of the rational approximation proof is unchanged. Both constructions keep all constraints coupled to the original coordinate vector.

\begin{remark}\label{rem:replication}
For positive rational parameters one may reduce to a common integer cap. Choose an integer $M$ divisible by all their numerators. Then $k_i=M/M_i$ is a positive integer. Splitting each bin into $k_i$ equal tagged copies increases its entropy by $\log k_i$, so the new cap is $\log M$. The direct proof above keeps the original alphabets.
\end{remark}

\section{Local paths and finite rational contacts}\label{sec:geometry}
We retain the notation of Theorem~\ref{thm:density}. The affine comparison forms also describe the geometry of feasible points near a closed entropy boundary.

\begin{corollary}\label{cor:segments}
Given $p\in E$ and a neighborhood $O$ of $p$, there are a rational $u\in E\cap W_p\cap O$ and a relatively open convex ball $B\subset W_p$ about $u$ such that
\[
 \conv(\{p\}\cup B)\subset E\cap O.
\]
Every originally irrational marginal has strict entropy slack on this convex hull away from $p$. Originally rational marginals are fixed. If $u\ne p$, the segment $(p,u]$ lies in the relative interior of $E\cap W_p$.
\end{corollary}
\begin{proof}
In the density proof choose $u$ and a small ball around it preserving all its strict comparison inequalities and positive signs. At a tight zero-tensor index the comparison form is identically zero on $W_p$. The other comparison forms are positive at $u$ and nonnegative at $p$, and hence nonnegative on the hull. Formula~\eqref{eq:kl} proves feasibility throughout.

For each originally irrational marginal $s_i$, the rational vector $r_i(u)$ differs from $s_i$. Shrink $B$ to avoid every affine set $r_i(z)=s_i$. On a segment from $p$ to any $b\in B$, at positive parameter the marginal differs from $s_i$, so the KL term is strictly positive. For each $0<\tau\le1$, the relatively open set $(1-\tau)p+\tau B$ is contained in $E\cap W_p$. This proves the interior assertion. All choices can be made in a convex neighborhood contained in $O$. If $W_p$ is a point, then $p$ is rational and the assertion uses $B=\{p\}$.
\end{proof}

\begin{corollary}\label{cor:components}
Every path component of $E$ has dense rational points. Every isolated point of $E$ is rational.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:segments} in arbitrarily small neighborhoods. The resulting rational point is joined to the original point by a segment in $E$. At an isolated point it must equal that point.
\end{proof}

For a tight index at $p$, write $g_i^p$ for the linear part of $C_i$. In particular, on $V_p$ it is the derivative of the entropy gap.

\begin{proposition}[Noncancellation on the rational affine space]\label{prop:noncancellation}
The restriction $g_i^p|_{V_p}$ vanishes exactly when $r_i(p)$ has algebraic entries. If $\lambda_i\ge0$ at tight indices and $\sum_i\lambda_i g_i^p|_{V_p}=0$, every term with $\lambda_i>0$ vanishes separately.
\end{proposition}
\begin{proof}
An algebraic tight marginal has zero tensor by Theorem~\ref{thm:algebraic}, and its comparison form vanishes on $W_p$. For a nonalgebraic marginal Lemma~\ref{lem:common-direction} gives $g_i^p(\delta p)>0$. The same direction works for all such indices. Evaluating the proposed nonnegative relation there proves the second assertion.
\end{proof}
The space $W_p$ can be smaller than the affine hull of the minimal face of $P$. Positive gradient cancellations on that larger face are possible; the forced mixtures in Section~\ref{sec:forced} give examples.

\begin{lemma}[Uniqueness of a contact]\label{lem:contact}
Let $F$ be a face of $P$, put $V_F=\operatorname{span}_{\R}(F-F)$, and let $u\in E\cap\relint F$. Suppose a nonempty set $J$ of tight indices admits positive numbers $\lambda_i$ with
\begin{equation}\label{eq:contact}
 \sum_{i\in J}\lambda_i g_i^u|_{V_F}=0.
\end{equation}
If $x\in F$ is tight at every index in $J$, then $r_i(x)=r_i(u)$ for all $i\in J$.
\end{lemma}
\begin{proof}
A nonnegative affine bin zero at $u\in\relint F$ is zero on all of $F$. Thus \eqref{eq:kl}, using $r_i(u)$ as reference, gives
\[
 g_i^u(x-u)=-\KL(r_i(x)\Vert r_i(u)).
\]
The positive weighted sum of these nonpositive quantities is zero by \eqref{eq:contact}. Each divergence is zero.
\end{proof}

\begin{theorem}[Finite rational contact decomposition]\label{thm:contact-decomposition}
The set $E$ is a finite union of closures of sets
\begin{equation}\label{eq:contact-pieces}
 \{x\in Q:H(r_i(x))<\log M_i\ (i\in I')\},
\end{equation}
where $Q$ is a rational polyhedron contained in $P$ and $I'\subseteq I$. On each $Q$, every removed marginal $i\in I\setminus I'$ is fixed at a rational vector having entropy $\log M_i$. The empty list of strict inequalities is allowed.

In particular, if there is no point with all caps strict, a finite list of rational tight marginal patterns covers $E$: at every feasible point at least one marginal equals one of those rational patterns.
\end{theorem}
\begin{proof}
For every face $F$ and nonempty $J\subseteq I$ with $|J|\le\dim F+1$, consider whether \eqref{eq:contact} holds at some rational point $u\in E\cap\relint F$, all indices in $J$ being tight. If so, choose one such $u_{F,J}$. Lemma~\ref{lem:contact} makes its marginal values on $J$ unique. Put
\[
 Q_{F,J}=F\cap\{x:r_i(x)=r_i(u_{F,J})\ (i\in J)\}.
\]
This is a rational polyhedron. Write $S$ for the set in $P$ with every entropy cap strict. We claim
\begin{equation}\label{eq:first-decomposition}
 E=\overline S\ \cup\!\bigcup_{F,J}
 \bigl\{x\in Q_{F,J}:H(r_i(x))\le\log M_i\ (i\notin J)\bigr\}.
\end{equation}
Every piece on the right is closed and contained in $E$.

Take a rational $u\in E$ and its minimal face $F$. If it has no tight index it lies in $S$. If there is a direction in $V_F$ on which every tight gradient is positive, a short forward displacement gives a point in $S$ arbitrarily close to $u$, by the comparison identity. Otherwise separation places zero in the convex hull of the tight restricted gradients. Carath\'eodory's theorem and removal of zero coefficients give \eqref{eq:contact} on at most $\dim F+1$ indices. Contact uniqueness places $u$ in the chosen $Q_{F,J}$. There are finitely many faces and subsets, so the right side of \eqref{eq:first-decomposition} is closed. Theorem~\ref{thm:density} proves equality.

If $S$ is empty this is the asserted finite cover. In the other pieces the marginals in $J$ are fixed at rational tight values and their caps can be removed. Repeat the same argument on each rational polyhedron $Q_{F,J}$. Every nontrivial branch removes at least one index, so after at most $|I|$ levels all final pieces are closures of sets of the form \eqref{eq:contact-pieces}.
\end{proof}
This is a finite structural decomposition. Its proof supplies no explicit bound for denominators of contact representatives. For a witness table each new equation fixes a sum of entries of the same original joint row vector.

If a cap parameter is below one, feasibility is empty. A parameter equal to one forces a point mass. An empty cap family gives the usual rational density in a rational polyhedron. These cases are already included in the proofs.

\section{Compatible witness tables and a common integer population}\label{sec:tables}
Let $T$ be a tree on $C$, $|C|=c\ge1$. At $i\in C$ take a complete multipartite module with $k_i\ge1$ nonempty parts. Join modules over a tree edge by all possible edges and adjoin a witness adjacent precisely to its own module. A perfect law allows every edge to determine the secret and makes the joint shares of each independent set independent of it. One representative per part suffices: copies of its share can be given to all other members of that part.

For an integer $t\ge2$ write
\[
 q=t^c,\qquad M=t^{2c-1},\qquad R=M/q=t^{c-1},\qquad
 \alpha=2-1/c.
\]
The core bound of Csirmaz and Tardos~\cite{CT} gives the lower entropy ratio $\alpha$. Yeo~\cite[Theorem~1.3]{YG} proves this is the unrestricted optimum for these substitutions and that equality of the fixed-size infimum with $\alpha$ implies finite attainment. His necessary numerical conditions include $q>\max_i k_i$; his numerical sufficiency assertion in that theorem is for prime powers. We retain the uniform secret of size $q$ and the exact share caps $\log M$. Throughout this paper, an \emph{optimal realization at size $q$} means one attaining the unrestricted ratio $\alpha$; its existence at that size is not presupposed.

\subsection{The equality input and conditional supports}
Choose one representative $X_i$ in each module and write $Y_i$ for its witness, $d=H(S)$. We recall the needed parts of Yeo's core equality theorem~\cite[Theorem~3.1]{YG}. Its hypotheses are privacy of $Y_C$ and of every $(X_i,Y_{-i})$, and recovery by $(X_i,Y_i)$ and pairs on tree edges.

If $(A,W)$ and $(B,W)$ are private and $(A,B,W)$ recovers $S$, the two expansions of $I(A;B,S\mid W)$ give
\[
 I(A;B\mid S,W)=d+I(A;B\mid W).
\]
Order the tree with parents first. Independently order the witnesses, writing $F_i$ for the witnesses preceding $i$. Chain rules give
\begin{equation}\label{eq:core-bound}
 cd\le I(X_C;Y_C\mid S)\le H(X_C\mid S)
 \le\sum_i H(X_i)-(c-1)d-\sum_{ij\in E(T)} I(X_i;X_j).
\end{equation}
For the last bound, condition each representative only on its parent when upper bounding its conditional entropy. In the witness expansion the summand at $i$ equals
\[
 d+I(X_i;Y_i\mid Y_{F_i})
   +I(Y_i;X_{-i}\mid S,X_i,Y_{F_i}).
\]
At equality in the core sum bound every slack vanishes. In particular $H(X_C\mid S,Y_C)=0$, the endpoints of every tree edge are independent, and the two displayed conditional mutual informations vanish for every witness ordering. Putting $i$ first gives $X_i\perp Y_i$.

Yeo's equality theorem further gives uniformity of the secret and of each core share on its support. Every finite optimal representative is therefore uniform on $M$ labels. Uniformity of the secret can also be seen by replacing its prior by the uniform prior on the same support while retaining the conditional share laws. Privacy keeps the private-view distributions unchanged and recovery persists. Any strict increase of $H(S)$ would violate the core sum bound. Uniformity of the core shares uses the full equality theorem, including its separation argument across an edge.

For clarity we record the conditional calculation used in the table proof. Fix $K\subseteq C$, put $B=C\setminus K$, and place the witnesses in $B$ first. At a supported outcome, the vanishing terms, recovery and privacy give for $i\in K$
\[
 \Pr(y_i\mid s,x_K,y_{F_i})
 =\Pr(y_i\mid s,x_i,y_{F_i})
 =q\Pr(y_i\mid y_{F_i}).
\]
The factor $q$ is the ratio of the posterior probability of the decoded secret to its probability given $(x_i,y_{F_i})$. Multiplication and then Bayes' formula give
\begin{equation}\label{eq:conditional-core}
 \Pr(y_K\mid s,x_K,y_B)=q^{|K|}\Pr(y_K\mid y_B),
 \qquad
 \Pr(x_K\mid s,y_B)=q^{-|K|}
\end{equation}
on the corresponding supports. Here $S\perp Y_C$ and $X_K$ is determined by $(S,Y_C)$. Every supported $(s,x_K,y_B)$ has a supported extension, so the conditional support has exactly $q^{|K|}$ elements. This holds for every $K$. To prove privacy one must also identify those supports across secrets.

\subsection{The three tests and the balance equations}
The following finite data are Yeo's~\cite[Theorem~6.5, (6.12)]{YG}. Put $[n]=\{0,\ldots,n-1\}$. At witness $i$ take a finite alphabet $B_i$ of distinct tuples of maps
\[
 d_{ia}(b,\cdot):[M]\longrightarrow[q],\qquad
 b\in B_i,\quad 1\le a\le k_i,
\]
each having exactly $R$ preimages of every secret. Thus
\[
 |B_i|\le \left(\frac{M!}{(R!)^q}\right)^{k_i}.
\]
This bound counts balanced decoder tuples. A witness entropy bound alone does not give a support bound of $M$.

Choose a nonempty set $\Omega\subseteq\prod_i B_i$ and labels $F_{ia}(s,y)\in[M]$ for every $s\in[q]$, $y\in\Omega$. Use $y_{-K}=y_{C\setminus K}$. All designated rows, even those later given zero weight, must pass the following tests.
\begin{enumerate}
\item $d_{ia}(y_i,F_{ia}(s,y))=s$. For every fixed adjacent pair of representatives, equality of its ordered label pair at $(s,y)$ and $(s',y')$ implies $s=s'$. This includes distinct parts within a module and every pair across a tree edge.
\item On each nonempty line $\Lambda_i(w)=\{y\in\Omega:y_{-i}=w\}$ the set
\[
 L_{ia}(w)=\{F_{ia}(s,y):s\in[q],\ y\in\Lambda_i(w)\}
\]
has size $q$ for every part $a$.
\item For independent $K\subseteq C$, one part $a_i$ at each $i\in K$, and fixed $w$, the set
\[
 \{(F_{ia_i}(s,y))_{i\in K}:s\in[q],\ y\in\Omega,
                      \ y_{-K}=w\}
\]
has size at most $q^{|K|}$. Each tuple uses one common secret, and the union is over all secrets.
\end{enumerate}
We call such data a \emph{compatible witness table} $\mathcal T$. Its row polytope consists of probability vectors on $\Omega$ satisfying, for every line, part, secret and $x\in L_{ia}(w)$,
\begin{equation}\label{eq:line}
 q\sum_{\substack{y\in\Lambda_i(w)\\F_{ia}(s,y)=x}}p_y
       =\sum_{y\in\Lambda_i(w)}p_y.
\end{equation}
Set $r_{ib}(p)=\sum_{y:y_i=b}p_y$ and
\[
 E_{\mathcal T}=\{p\in P_{\mathcal T}:H(r_i(p))\le\log M\ (i\in C)\}.
\]

\begin{proposition}[Yeo's compatible-table reduction]\label{prop:table}
An optimal realization at size $q$ exists exactly when $E_{\mathcal T}$ is nonempty for some compatible table. For every $p\in E_{\mathcal T}$, sampling uniform $S$ independently of $Y\sim p$, and giving the shares $Y_i$ and $F_{ia}(S,Y)$, produces a perfect optimal scheme.
\end{proposition}
\begin{proof}
For necessity take a finite attaining law and one representative per part. Each representative belongs to a transversal, so it is uniform on $M$ labels and independent of its own witness. Counting the labels decoded to each secret gives balanced maps. Merge witness values with identical complete decoder tuples. Recovery and privacy persist and witness entropies do not increase. Reapply core equality after merging: every representative is deterministic given the secret and the merged witnesses. Take the positive witness rows and record the labels.

Recovery gives test~(i). For independent $K$ the view $(X_K,Y_{-K})$ is private. The conditional supports in \eqref{eq:conditional-core} consequently agree across secrets. A singleton gives test~(ii) and \eqref{eq:line}; general independent $K$ gives test~(iii).

Conversely test~(i) gives every edge decoder, and all witnesses together are private by construction. On a positive line, test~(ii) and \eqref{eq:line} give the uniform distribution on the same $q$ labels at every secret. Hence every $(X_i,Y_{-i})$ is private. Zero-mass lines require no conditioning and satisfy the homogeneous equations.

These singleton conditions supply the core hypotheses on each transversal. Each representative uses at most $M$ labels, and
\[
 \sum_i H(X_i)\le c\log M=(2c-1)\log q.
\]
The core bound forces equality. Fix an independent $K$, chosen representatives there, and a supported $y_{-K}$; extend the representatives to a transversal. By \eqref{eq:conditional-core}, each secret has a uniform conditional law on $q^{|K|}$ tuples. Test~(iii) bounds the union of those supports by the same number, so they coincide. This proves privacy of $(X_K,Y_{-K})$.

An independent coalition selects at most one part in each chosen module, its chosen modules are independent in $T$, and its witnesses are outside those modules. It is a projection of a view just proved private, with possible repeated copies of coordinates. The all-witness view covers the empty selection. Every other coalition contains an edge. The remaining entropy conditions are exactly those on the witness marginals.
\end{proof}

\subsection{Rational replacement, integer counts and vertex lists}
\begin{theorem}\label{thm:integer}
On each compatible table, rational feasible laws are dense in $E_{\mathcal T}$ with exactly the same positive rows and every rational affine identity of the starting law preserved. The following are equivalent:
\begin{enumerate}
\item real feasibility on that table;
\item rational feasibility on that table;
\item existence of nonnegative integers $n_y$, $D=\sum_y n_y>0$, satisfying \eqref{eq:line} with $n_y$ in place of $p_y$, and
\begin{equation}\label{eq:counts}
 D^D\le M^D\prod_{b:N_{ib}>0}N_{ib}^{N_{ib}},
 \qquad N_{ib}=\sum_{y:y_i=b}n_y\quad(i\in C).
\end{equation}
\end{enumerate}
The three existence statements remain equivalent when the table may vary with the structural parameters fixed.
\end{theorem}
\begin{proof}
The row simplex and line equations are rational, and the witness marginals are rational linear maps. Apply Theorem~\ref{thm:density}. Equations $p_y=0$ persist, and sufficient proximity preserves every positive row. The table and its tests are unchanged.

There is also a direct check for every private view. If $V_A(s,y)$ is the observation of an independent coalition $A$, then for every $z,s,s'$ its privacy equation is
\[
 \sum_{y:V_A(s,y)=z}p_y=\sum_{y:V_A(s',y)=z}p_y.
\]
This is rational linear and is preserved by the same approximation. Uniform core marginals are rational affine conditions as well, so their entropies remain exactly $\log M$.

For a rational law clear denominators: $n_y=Dp_y$. Its $i$th histogram is $N_{ib}$ from the same row counts, and
\[
 D H(r_i(p))=D\log D-\sum_{b:N_{ib}>0}N_{ib}\log N_{ib}.
\]
Exponentiating gives \eqref{eq:counts}. Conversely divide the common counts by $D$ and reverse the calculation. For the varying-table assertion, apply the fixed-table result to the particular table furnished by real feasibility.
\end{proof}

The integer-power comparison in \eqref{eq:counts} is already present after Yeo's Theorem~6.5. Universal simultaneous rationalization supplies the new existence assertion. Giving row $y$ exactly $n_y$ tickets at each secret realizes the replacement on $qD$ equally likely secret-ticket outcomes. An irrational original law is approximated; it is not itself represented by a finite uniform population. This proves the rational replacement assertion in \cite[\S12]{YG}, without a classification of all feasible composite orders.

\begin{corollary}\label{cor:mixture}
For a prescribed finite list of rational points $v_j\in P_{\mathcal T}$, any feasible mixture $\sum_j\lambda_jv_j$ has feasible rational coefficient approximants with the same positive coefficient indices. Affine independence is unnecessary. In particular a feasible table has a rational feasible mixture of at most $c$ vertices.
\end{corollary}
\begin{proof}
Apply density to the coefficient simplex and the marginal maps $\beta\mapsto r_i(\sum_j\beta_jv_j)$. Nonnegativity gives the same positive rows when coefficient supports are fixed.

The existence of some feasible mixture of at most $c$ vertices is Yeo's separate face argument. In a face of dimension at least $c$, choose a nonzero tangent annihilating the first $c-1$ entropy differentials; choose its sign so the last differential is nonpositive. Zero bins vanish identically on the face, so differentiation is legitimate in its relative interior. Concavity keeps every entropy below its starting value up to the boundary. Iterate, then apply Carath\'eodory on a face of dimension at most $c-1$. Rationalizing that vertex list proves the assertion. This face reduction may change the initial positive rows.
\end{proof}
If all but at most one witness alphabet have size at most $M$, those entropy caps hold automatically. Minimizing the remaining concave entropy at a vertex gives Yeo's restricted one-vertex conclusion.

\begin{corollary}[Fixed finite perfect schemes]\label{cor:perfect}
For a finite perfect secret-sharing scheme with a fixed strictly positive rational secret prior, rational joint laws are dense among laws with the same recovery support and any prescribed finite family of rational-affine marginal entropy caps with positive algebraic parameters. They preserve the prior, privacy, recovery and support.
\end{corollary}
\begin{proof}
Write $\mu_{s,z}$ for the finite joint law and $\pi_s$ for the prior. Keep the equations for $\pi$, the original zero coordinates, and for every unauthorized view $C$ and observation $a$ impose
\[
 \sum_{z:z_C=a}\mu_{s,z}
   =\pi_s\sum_{s',z:z_C=a}\mu_{s',z}.
\]
These are rational linear. Original recovery means that observation supports at distinct secrets are disjoint for authorized views; keeping the joint support preserves this. Every finite deterministic observation has a rational linear marginal. Apply Theorem~\ref{thm:density}. For rational replacements, clearing denominators of $\mu_{s,z}/\pi_s$ gives a common number of conditional tickets per secret.
\end{proof}

\begin{theorem}[Finite-table decision]\label{thm:decision}
Feasibility of a specified finite compatible table with positive rational cap parameters is decidable by finite exact tests in a terminating exhaustive procedure. With structural parameters fixed, the same is true after quantifying over compatible tables. No complexity bound is asserted.
\end{theorem}
\begin{proof}
The row polytope is compact. At stage $m$, intersect it with the finitely many closed coordinate cubes of mesh $1/m!$ in its bounding cube. Discard empty cells and enumerate the vertices of each remaining rational polytope. Accept if any vertex satisfies every cap. Reject if each cell has some cap strictly violated at all of its vertices. Rational entropy comparisons are exact integer-power comparisons after clearing denominators of the cap as well as the probabilities.

Concavity makes rejection sound: if all vertices of a cell strictly violate one cap, so does every point in that cell. If feasibility holds, density gives a rational feasible point of denominator $D$. For $m\ge D$ it is a grid corner and hence a vertex of any clipped cell containing it, so acceptance occurs. If feasibility fails, the open sets where one cap is violated cover the compact polytope. The Lebesgue number lemma ensures that all sufficiently small nonempty cells lie in one such set, so rejection occurs.

There are finitely many balanced decoder tuples within the explicit alphabet bounds, finitely many row subsets and finitely many label maps. Enumerating these and testing compatibility reduces the varying-table problem to finitely many fixed-table decisions.
\end{proof}
This procedure is a consequence of density and compactness. It has not been used here to decide the open order-$36$ instance.

\section{Common witness incidence and product replacement}\label{sec:incidence}
Suppose $q=t^2$, $M=t^3$, and consider any finite optimal law restricted to one representative per part in two nonempty modules. All coalition statements in this section refer to this reduced graph; a scheme on it extends to larger parts by giving copies. Write $X_i$ for the left representatives, $Z_j$ for the right representatives, and $U,V$ for their respective witnesses. Let $\mathcal U,\mathcal V$ be the positive marginal alphabets, with joint law $p$ and marginals $\mu,\nu$. The maximal private views are
\[
 (U,V),\qquad (X_i,V),\qquad (Z_j,U).
\]
Every two distinct representatives recover the secret. For each cross pair, core equality gives independent uniform $X_i,Z_j$ on $M$ labels, and separately $X_i\perp U$ and $Z_j\perp V$. All representatives are deterministic given $(S,U,V)$.

Conditional uniformity and privacy give $q$-sets $A_i(v)$ and $B_j(u)$ such that
\[
 X_i\mid(S=s,V=v)\sim\operatorname{Unif}(A_i(v)),\qquad
 Z_j\mid(S=s,U=u)\sim\operatorname{Unif}(B_j(u)).
\]
These sets are independent of $s$. Let $L_i(u,s)$ and $R_j(v,s)$ be the preimages of $s$ under the respective own decoders $d_i(u,\cdot)$ and $e_j(v,\cdot)$. They have size $t$. For each cross pair let $N_{ij,s}$ be the zero-one matrix of its decoder for secret $s$, with left labels indexing rows. Every row and column has $t$ ones: the cross pair is uniform on the full product, and the secret is uniform given either coordinate.

\begin{theorem}[Common cross integer]\label{thm:incidence}
For every $u,v,s$, including pairs $(u,v)$ of zero joint probability, there is a common integer
\begin{equation}\label{eq:incidence}
 m_s(u,v)=|L_i(u,s)\cap A_i(v)|=|R_j(v,s)\cap B_j(u)|
\end{equation}
independent of $i,j$. It satisfies $0\le m_s(u,v)\le t$ and $\sum_s m_s(u,v)=q$. On every positive witness pair, $m_s(u,v)=1$ for all secrets.
\end{theorem}
\begin{proof}
Fix $u,s,i,j$. Every $z\in B_j(u)$ occurs given $u,s$ and has an $s$-neighbor in $L_i(u,s)$. The $t$ rows of that set contain exactly $t^2=q$ ones, all needed to cover these $q$ columns once. Reversing the sides gives the second identity in
\begin{equation}\label{eq:incidence-matrices}
 N_{ij,s}^{\mathsf T}\one_{L_i(u,s)}=\one_{B_j(u)},\qquad
 N_{ij,s}\one_{R_j(v,s)}=\one_{A_i(v)}.
\end{equation}
The scalar $\one_{L_i}^{\mathsf T}N_{ij,s}\one_{R_j}$ equals both intersection sizes in \eqref{eq:incidence}. One expression depends only on $i$ and the other only on $j$. Both sides have representatives, so the integer is common. The sets $L_i(u,s)$ partition the left alphabet, giving its sum and bounds. On a positive pair every secret occurs by privacy and contributes at least one intersection element. The sum of $q$ entries is $q$, so all are one.
\end{proof}

Define
\[
 \Gamma=\{(u,v):m_s(u,v)=1\text{ for all }s\},\qquad
 \rho=\mu\otimes\nu.
\]
Thus $\supp p\subseteq\Gamma\subseteq\mathcal U\times\mathcal V$.

\begin{theorem}[Independence on retained data]\label{thm:product}
Keep the positive witness alphabets, their marginal laws, the own decoders, and the conditional supports $A_i(v),B_j(u)$. There is an optimal realization on these data with joint witness law $\rho$ exactly when $\Gamma=\mathcal U\times\mathcal V$. If it exists, all original core-pair decoders and all labels on previously supported secret-row pairs can also be retained.
\end{theorem}
\begin{proof}
With product witnesses every pair has positive probability. Every secret occurs there, so the intersections in \eqref{eq:incidence} are nonempty. Their sum forces the criterion.

Conversely, sample $S$ independently of the product witnesses and take the unique element of each intersection as the new label. This gives own recovery and agrees with every old supported label. For a chosen left label $x$, the second identity in \eqref{eq:incidence-matrices} gives a unique $s$-neighbor in $R_j(v,s)$. The first identity places it in $B_j(u)$, so it is the chosen right label. Thus all cross decoders persist.

For same-side recovery fix $s,u,v$ and a right representative $j$. Its new label $z$ lies in $B_j(u)$ and therefore occurs in the old law at $s,u$. On that old outcome every left label is the unique $s$-neighbor of $z$ in its respective $L_i(u,s)$, by \eqref{eq:incidence-matrices}. The entire new left tuple thus occurs together at the same secret in the old law. All original left-pair decoders apply. The dual argument treats right pairs.

For each $x,s$, the two separate independences $X_i\perp U$ and $X_i\perp S$ in the original law give
\begin{equation}\label{eq:decoder-mass}
 \sum_{u:d_i(u,x)=s}\mu_u=\Pr(S=s\mid X_i=x)=1/q.
\end{equation}
At fixed $s,v$ in the product law, a label $x\in A_i(v)$ is selected exactly for these $u$; no other label is selected. The original uniform conditional law, and hence privacy of $(X_i,V)$, is preserved. Dually so is privacy of $(Z_j,U)$. Joint witness privacy is by construction. These are all maximal private views, and the witness and core marginal entropies are unchanged.
\end{proof}
The replacement may fill previously absent witness pairs. Failure of the criterion concerns the retained decoders and conditional supports; it does not preclude a new choice of those data.

\subsection{Missing pairs, cycles and mutual information}
Uniformity of $X_i$ and its conditional laws gives, for every left label $x$,
\[
 \sum_{v:x\in A_i(v)}\nu_v=q/M=1/t.
\]
Summing over $L_i(u,s)$, and summing \eqref{eq:decoder-mass} over $A_i(v)$, yields
\begin{equation}\label{eq:incidence-margins}
 \sum_v\nu_v m_s(u,v)=1,\qquad
 \sum_u\mu_u m_s(u,v)=1.
\end{equation}

\begin{proposition}\label{prop:cycles}
The array $h_s(u,v)=\mu_u\nu_v(m_s(u,v)-1)$ has zero row and column sums and is supported on the missing-pair graph
\[
 (\mathcal U\times\mathcal V)\setminus\supp p.
\]
Each nonzero such array decomposes into weighted alternating cycles. For rational marginals one may clear denominators and use integer cycle weights.
\end{proposition}
\begin{proof}
The margins follow from \eqref{eq:incidence-margins}, and vanishing on the original support follows from Theorem~\ref{thm:incidence}. Orient positive entries from left to right and negative entries from right to left, with weight their absolute value. At every vertex inflow equals outflow. Following a positive flow gives a directed cycle. Subtracting its least edge weight removes an edge, and iteration terminates. In a bipartite graph these cycles alternate signs. Integer weights remain integers under this procedure.
\end{proof}

\begin{corollary}\label{cor:forest}
If the missing-pair graph is a forest, product replacement on the retained data is possible.
\end{corollary}
\begin{proof}
Eliminating leaves in a zero-margin array forces every entry to vanish. The marginal masses are positive, so $m_s(u,v)=1$ everywhere. Apply Theorem~\ref{thm:product}.
\end{proof}
A cycle is necessary for a nonzero deviation; the mere presence of a cycle is not sufficient. This forest is a graph of absent witness pairs, not the access-structure forest classified by Yeo.

\begin{theorem}\label{thm:information}
The original witness law satisfies
\begin{equation}\label{eq:information}
 -\log\rho(\Gamma)\le I(U;V)\le\log t,
 \qquad \rho(\Gamma)\ge1/t.
\end{equation}
Equality in the first inequality holds exactly when $p=\rho(\cdot\mid\Gamma)$.
\end{theorem}
\begin{proof}
Since $S\perp(U,V)$ and $X_i$ is determined by $(S,U,V)$,
\[
 H(U\mid V)=H(U\mid S,V)\ge H(X_i\mid S,V)=\log q.
\]
The cap $H(U)\le\log M$ gives the upper bound. Since $p$ is supported on $\Gamma$ and $\rho$ is positive on the product,
\[
 I(U;V)=\KL(p\Vert\rho)
 =\KL\bigl(p\Vert\rho(\cdot\mid\Gamma)\bigr)-\log\rho(\Gamma).
\]
Nonnegativity and its equality case prove the other assertions.
\end{proof}

\subsection{A connected example where product replacement fails}
\begin{example}\label{ex:connected}
Take $t=6$ and $J=(\Z/6\Z)^2$. For $x=(x_1,x_2)$ set
\[
 (\ell_0(x),\ell_1(x),\ell_2(x))=(x_1,x_2,x_1-x_2),
 \qquad (g_0(x),g_1(x),g_2(x))=(x_2,x_1,x_2).
\]
Any two distinct $\ell$ coordinates are bijective coordinates on $J$, as is each pair $(\ell_L,g_L)$: the determinants are units modulo six. Choose uniform $S\in J$, an independent uniform ordered pair $L,K\in\{0,1,2\}$ with $L\ne K$, and independent uniform scalars $a,b,c,d\in\Z/6\Z$. Put $U=(L,a,b)$, $V=(K,c,d)$. Determine $x,z\in J$ by
\[
 \ell_L(z)=a,\qquad\ell_K(x)=c,\qquad x-z=S,
\]
which has a unique solution. The two core shares are
\[
 X=(x,b+g_L(S)),\qquad Z=(z,d+g_K(S)).
\]
Their first coordinates recover $S$. The left own decoder recovers $(\ell_L(S),g_L(S))$ from $\ell_L(x)-a$ and its tail minus $b$. The right decoder uses $c-\ell_K(z)$ and its tail minus $d$.

At fixed $s,V$ and each permitted $L$, varying $a$ uniformly gives the six $x$ on $\ell_K(x)=c$. The independent tail is uniform. Thus $X$ is uniform on the same $36$ labels at every secret given $V$. The dual assertion holds for $Z$ given $U$. Together with the private joint witnesses these exhaust the maximal private views. The cores are uniform on $216$ symbols; each witness is uniform on $108$ symbols. The law is optimal and has $36\cdot6\cdot6^4=279936$ equal atoms. Equivalently, each pair of core labels and each ordered pair of distinct directions determines one atom, so every cross pair occurs six times.

The support graph replaces each vertex of a six-cycle by $36$ symbols and each edge by a complete bipartite graph. It is connected. At a missing pair $L=K$, the left conditional support requires $\ell_L(x)=c$, while its own decoder requires $\ell_L(x)=a+\ell_L(s)$ and fixes the tail. Consequently
\[
 m_s(u,v)=6\one_{\{\ell_L(s)=c-a\}}.
\]
No missing pair lies in $\Gamma$. Thus $\Gamma=\supp p$, $\rho(\Gamma)=2/3$ and $p=\rho(\cdot\mid\Gamma)$. In particular $I(U;V)=\log(3/2)$ and product replacement fails on the retained data.
\end{example}

\subsection{What the specified direction law forces}
\begin{proposition}\label{prop:direction-blocks}
Keep the uniform off-diagonal direction law, including all scalar witness symbols, from Example~\ref{ex:connected}. In any optimal scheme with these witnesses, conditioning on any allowed direction pair gives a perfect scheme with independent uniform witnesses on $36$ symbols each and uniform core marginals on $216$ symbols.
\end{proposition}
\begin{proof}
Fix a left representative and a label $x$, and let $n_K$ count the right witnesses of direction $K$ whose conditional support contains $x$. On a positive witness pair, varying the secret gives a bijection onto the left support by Theorem~\ref{thm:incidence}. Given $U=u$ of direction $L$, the $72$ right witnesses in the other directions are equiprobable. The independence of $X$ from $U$ gives
\[
 \frac{\sum_{K\ne L}n_K}{72\cdot36}=\frac1{216}.
\]
The three equations yield $n_K=6$ for every $K$.

For fixed $s$, let $d_L$ count the left witnesses in direction $L$ decoding $x$ to $s$. Every right direction contains some $v$ whose support contains $x$. Given this $v,s$, uniformity on its $36$ labels gives $\sum_{L\ne K}d_L=2$, so $d_L=1$ for all $L$. The right argument is identical. Restricted to one direction pair, these decoder counts give the uniform conditional laws on all lines and hence full privacy; recovery persists. The support counts give each core label probability $6/(36\cdot36)=1/216$.
\end{proof}

\begin{proposition}[A retained geometric obstruction]\label{prop:geometric}
Under the witness law of Proposition~\ref{prop:direction-blocks}, suppose at least one representative on each side retains its geometric conditional supports from Example~\ref{ex:connected}. Then neither side can have two representatives in an optimal scheme.
\end{proposition}
\begin{proof}
Let a right representative $Z$ retain these supports, and write $Q$ for its projected point in $J$. For any left label $x$ and secret $s$, Proposition~\ref{prop:direction-blocks} gives a left witness decoding $x$ to $s$ in each direction. By \eqref{eq:incidence-matrices}, all six $s$-neighbors of $x$ lie in the right supports at all these witnesses. Two different line directions fix one projected point. Hence $Q=f_{i,s}(X_i)$ at secret $s$. Conditional on $s$, $X_i$ and $Q$ are uniform on $216$ and $36$ labels, respectively; every fiber of $f_{i,s}$ has size six.

For fixed $s,v$, the right label lies in its six-element own-decoder preimage. Thus $D_s(v)=\supp(Q\mid s,v)$ has size at most six. The $36$-set $A_i(v)$ is contained in $f_{i,s}^{-1}(D_s(v))$, so counting gives equality and $|D_s(v)|=6$. Define $W_i(x)=\{v:x\in A_i(v)\}$. On every supported outcome,
\[
 W_i(X_i)=\{v:Q\in D_s(v)\}.
\]
This profile is therefore common to all left representatives.

If there are two left representatives, choose the geometric representative as the second and fix a label of the other with profile $w$. Every secret remains possible by privacy. Same-side recovery requires at least $36$ labels of the other with that profile. Since $w$ is nonempty, its profile class lies in one $36$-element support and thus has size exactly $36$. For the left representative retaining geometric supports, its profile determines its projected point and allows only the six tail values, a contradiction. Interchanging sides proves the other assertion.
\end{proof}
Both the specified witness law and the retained geometric supports are hypotheses of this proposition. The direction law by itself supplies the block statement, not this geometric contradiction.

\section{An optimal composite-order joint construction}\label{sec:joint}
\subsection{An exact criterion for a family of additive schemes}\label{sec:additive}\label{an-exact-criterion-for-a-family-of-additive-schemes}

Let \(G\) be an abelian group of order \(q=t^2\), and \(J\) a set of size \(q\). Let \(S,U,V\) be independent uniforms on \(G,J,J\). Use \(U,V\) as the left and right witnesses. For maps \(\phi_i,\psi_j:J\to G\) and \(P_j,Q_i:J\to[t]\), give the two sets of representatives

\begin{equation}
X_i=(S+\phi_i(U),Q_i(V)),\qquad
 Z_j=(S+\psi_j(V),P_j(U)).                                   \label{eq:masks}
\end{equation}

\begin{proposition}
\label{prop:additive}
With at least one representative on each side, \eqref{eq:masks} is perfect if and only if the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The masks \(\phi_i,\psi_j\) are bijections, as are differences of masks at every two distinct representative indices on the same side.
\item
  Each \(P_j,Q_i\) has \(t\) fibers of size \(t\).
\item
  For every \(i,j,a,b\) the map
\begin{equation}
P_j^{-1}(a)\times Q_i^{-1}(b)\longrightarrow G,\quad
   (u,v)\longmapsto \phi_i(u)-\psi_j(v)                        \label{eq:cross}
\end{equation}

is bijective.
\end{enumerate}

All core shares are then uniform on \(M=t^3\) symbols. For the full row set \(J^2\) the line polytope is a single rational point.
\end{proposition}

\begin{proof} Privacy of \((X_i,V)\) forces the law of \(\phi_i(U)\) to be invariant under every translation, hence uniform. Equal cardinalities give bijectivity. The right side follows from \((Z_j,U)\). If a same-side difference repeats at \(u,u'\), hold \(v\) fixed and replace \(s\) by \(s+\phi_i(u)-\phi_i(u')\). Both labels agree, so recovery forces the secrets equal and bijectivity forces \(u=u'\). The right side is identical. Two pairs with equal difference in a cross cell give the same collision by translating \(s\) in this manner. Equal secrets then imply agreement of both input coordinates. Thus each of the \(t^2=q\) cells has size at most \(q\). Their sizes total \(q^2\), so each has size \(q\) and \eqref{eq:cross} is bijective. Summing over one cell index at a time proves balance of both partitions.

Conversely, own-witness edges recover by subtraction. Same-side differences determine the common input. On a cross edge, the tails give the cell and \eqref{eq:cross} gives both inputs from the difference. Every private view is a projection of \((U,V)\), \((X_i,V)\) or \((Z_j,U)\). These laws are independent of the secret by the mask permutations. The two coordinates in each core label are independent uniforms of sizes \(q,t\). This proves perfection and optimality by \eqref{eq:core-bound}.

Each decoder subtracts the corresponding mask from the first coordinate, ignoring the tail. It has \(t\) preimages per secret and the decoder tables are distinct by bijectivity. Each line has a fixed tail, so tests 2 and 3 hold. Equation \eqref{eq:line} requires \(p_{uv}=p_V(v)/q=p_U(u)/q\) for all \(u,v\), forcing \(p_{uv}=1/q^2\). \end{proof}

Condition \eqref{eq:cross} has a useful interpretation. For fixed \(i,j\) take all nonzero differences of \(\phi_i\) within individual \(P_j\)-fibers, and all nonzero differences of \(\psi_j\) within individual \(Q_i\)-fibers. Subject to conditions 1 and 2, the two sets must be disjoint, and this suffices. A shared difference is precisely a collision in one of the cells. The separate mask permutations and their same-side differences give no such cross test on the chosen partitions.

\subsection{Four left and three right representatives}\label{sec:four-three}\label{four-left-and-three-right-representatives}

\begin{theorem}
\label{thm:four-three}
For \(t=6\) the seven masks and five partitions in Appendix~\ref{app:joint} give a rational optimal law for \((k_1,k_2)=(4,3)\).
\end{theorem}

\begin{proof} Use \(G=\mathbb F_2^2\times\mathbb F_3^2\) and \(J=[36]\). Each row in Appendix~\ref{app:joint} has the form \[
 f(\alpha+12h)=(b_\alpha,z_\alpha+h w),\qquad
 0\le\alpha<12,\quad h\in\mathbb F_3 .
\] The array of \(12\) pairs \((b_\alpha,\det(w,z_\alpha))\) enumerates \(\mathbb F_2^2\times\mathbb F_3\) for every mask and for each same-side difference. Indeed Appendix~\ref{app:joint} supplies a direct small check of these entries. Since \(w\ne0\), the determinant indexes the cosets of its line, proving the required permutations. Every partition pairs base indices and retains all three \(h\) values, giving six cells of size six.

For each cross pair, the possible nonzero binary differences over the paired base indices of the two relevant partitions are disjoint, as tabulated in Appendix~\ref{app:joint}. There are no zero binary differences. Two distinct nonzero vectors in the binary plane are a basis. Hence the binary output of \eqref{eq:cross} determines the two base indices inside the cell. The two ternary slopes on opposite sides are independent, so the ternary output then determines the remaining digits. This proves every one of the \(4\cdot3\cdot6^2=432\) bijections. Proposition~\ref{prop:additive} applies. \end{proof}

The joint experiment has \(36^3=46{,}656\) equally likely outcomes. Its \(28\) recovering edges consist of \(21\) pairs of representatives and seven own-witness pairs. Its eight maximal private views are precisely the ones in Proposition~\ref{prop:additive}. The mask rows come from Abel's design \cite{CD}. The paired partitions supply the additional common realization needed for the edges between modules.

In particular the displayed law has the exact entropies
\[
 H(S)=H(U)=H(V)=\log36,\qquad
 H(X_i)=H(Z_j)=\log216
 \quad(0\le i<4,\ 0\le j<3).
\]

\section{The cost of extending a prescribed joint law}\label{sec:extension}
An extension below is any joint law with the given marginal on the secret and all existing shares. The added representative is discrete, with a finite or countable alphabet, and may use arbitrary conditional probabilities and fresh randomness. We do not require the enlarged law to have form \eqref{eq:masks}.

\subsection{Atomwise reduction}\label{atomwise-reduction}

Retain \(U,V\), one left representative \(X=(S+\phi(U),Q(V))\) with \(\phi\) bijective and \(Q\) balanced, and three right representatives \(Z_j=(S+\psi_j(V),P_j(U))\). Suppose their old law is as in Section~\ref{sec:additive}. Denote a new right representative by \(T\) and assume that the enlarged joint law is perfect. Of the new requirements, Lemma~\ref{lem:extension-atom} uses only privacy of \((U,T)\) and recovery of the secret from \((V,T)\), from \((X,T)\) and from each \((Z_j,T)\) for \(j=0,1,2\).

\begin{lemma}
\label{lem:extension-atom}
For each positive atom \(\tau\) of \(T\), put \(a_u=\Pr(T=\tau\mid U=u)\) and \(B=\{u:a_u>0\}\). There is a bijection \(\theta:J\to G\) such that every \((u,v)\in B\times J\) occurs at that atom with \(S=\theta(v)\). Moreover \[
 \Pr(T=\tau)\le |B|/q^2,\qquad |B|\le t,
\] and each \(\theta+\psi_j\) is a bijection.
\end{lemma}

\begin{proof} Privacy of \((U,T)\) makes \(S\) uniform conditional on \(U=u,T=\tau\) for each \(u\in B\). Recovery from \((V,T)\) assigns at most one secret to each \(v\). There are \(q\) secrets and \(q\) possible \(v\)'s, so all \(v\)'s occur and the decoder is bijective. It is common to all \(u\) since the decoder sees only \(V,T\). For every pair in \(B\times J\), \[
 \Pr(S=\theta(v),V=v,T=\tau\mid U=u)=a_u/q
 \le \Pr(S=\theta(v),V=v\mid U=u)=q^{-2}.
\] Thus \(a_u\le1/q\), which gives the atom bound by averaging over \(U\).

The map \((u,v)\mapsto(\theta(v)+\phi(u),Q(v))\) on \(B\times J\) is injective. A collision forces equal secrets by recovery from \(X,T\), then equal \(v\) by \(\theta\) and equal \(u\) by \(\phi\). The range has size \(qt\), giving \(|B|\le t\). Fixing one \(u\in B\) leaves \(P_j(u)\) constant. Recovery from \(Z_j,T\) now forces \(v\mapsto\theta(v)+\psi_j(v)\) to be injective, hence bijective. This uses the required new edges to the old right representatives. \end{proof}

\subsection{A parity obstruction}\label{a-parity-obstruction}

Assume \(t\equiv2\pmod4\) and that there is a surjective group homomorphism \(G\to\mathbb F_2^2\). View each nontrivial sign character \(\chi\) of the quotient as a character on \(G\). Suppose for each such \(\chi\) there are two right rows \(j,k\) such that on every \(Q\)-cell \(C\) the two signs \(\chi(\psi_j(v)),\chi(\psi_k(v))\) are individually balanced and their product is constant, say \(\epsilon_C\). Require \(\epsilon_C=1\) on exactly half the cells. This follows automatically from the same-side difference permutation if the products are constant.

\begin{theorem}
\label{thm:extension}
Under these assumptions every perfect extension by a discrete right share \(T\) satisfies

\begin{equation}
\sup_\tau\Pr(T=\tau)\le\frac{t-1}{t^4},\qquad
 H(T)\ge\log\frac{t^4}{t-1}+\frac{\log(t-1)}{t^4}>\log(t^3).
 \label{eq:extension}
\end{equation}
\end{theorem}

\begin{proof} Suppose \(|B|=t\) at an atom in Lemma~\ref{lem:extension-atom}. Write \(A=\phi(B)\). Some nontrivial binary character has \(\sum_{a\in A}\chi(a)\ne0\). Otherwise the four counts in the quotient would be equal by inversion of the four binary character sums, impossible since \(4\nmid t\). On each \(C\) the injection of Lemma~\ref{lem:extension-atom} gives a bijection \(A\times C\to G\), \((a,v)\mapsto a+\theta(v)\), by equal sizes. Consequently \[
 0=\sum_{g\in G}\chi(g)=
 \left(\sum_{a\in A}\chi(a)\right)\left(\sum_{v\in C}\chi(\theta(v))\right).
\] Thus \(\chi\circ\theta\) is balanced on each \(C\). Take the two right rows for this character and put \[
 c_C=\sum_{v\in C}\chi(\theta(v))\chi(\psi_j(v)).
\] Two balanced sign vectors of the same length differ in an even number of positions. Hence \(c_C\equiv t\equiv2\pmod4\). The two permutations \(\theta+\psi_j\) and \(\theta+\psi_k\) force \[
 \sum_C c_C=\sum_C\epsilon_C c_C=0 .
\] The \(t/2\) terms with positive \(\epsilon_C\) must sum to zero. Their number is odd and each is \(2\) modulo four, a contradiction.

It follows that \(|B|\le t-1\), giving the atom bound. Set \(N=t^4\), \(b=(t-1)/N\). Among laws with masses at most \(b\), entropy is minimized by filling as many atoms as possible to \(b\) and leaving at most one smaller atom. Indeed, for two intermediate masses of fixed sum, concavity permits moving to an endpoint of their allowed interval without increasing entropy. Iteration proves this for finite laws. For a countable law, combine a sufficiently small tail into a single mass at most \(b\), which can only reduce entropy. Since \(N\equiv1\pmod{t-1}\), one minimizing distribution has \((N-1)/(t-1)\) entries of mass \(b\) and one of mass \(1/N\). Evaluating its entropy gives \eqref{eq:extension}. Attainability of this bound by an extension is not asserted. \end{proof}

\subsection{The same target graph with different old laws}\label{the-same-target-graph-with-different-old-laws}

\begin{theorem}
\label{thm:odd-separation}
For each \(t=6m\) with \(m\) positive and odd, there exist two rational optimal laws on the three-by-three graph. One has an optimal extension to the three-by-four graph. For the other, every perfect extension by a fourth right part obeys \eqref{eq:extension}, even if it uses additional randomness. A perfect extension of this second law exists with \(H(T)=\log(2t^3)\).
\end{theorem}

\begin{proof} First take \(t=6\) and \(X=X_0\). The \(Q_0\) pairs of base indices in the order of their cell labels are \[
 (0,10),\ (1,7),\ (2,5),\ (3,6),\ (4,11),\ (8,9).
\] Using the encoding \(2a+b\) of the binary quotient, the differences of the two binary values at each such pair in the rows \(\psi_0,\psi_1,\psi_2\) are respectively \(1,2,3\). Every nontrivial character is negative on exactly two of those three nonzero vectors. Those two rows give balanced signs within each cell since each base index has three digits. Their product is constant there, and the same-side difference permutation gives three positive and three negative cells. Theorem~\ref{thm:extension} applies. In particular \[
 H(T)\ge\log216+\log(6/5)+\frac{\log5}{1296}.
\] At least \(\lceil1296/5\rceil=260\) symbols are necessary. Deleting one left representative other than \(X_0\) retains the proof and gives the required obstructed three-by-three law. Interchanging sides of the original four-by-three construction gives an optimal three-by-four law. Removing its last right representative supplies the other old law, with an optimal extension.

For an explicit larger-entropy extension of the obstructed law, use the additional row \(\nu\) of Appendix~\ref{app:joint} and set \[
 T=(S+\nu(V),\,U\bmod12).
\] The row and its differences from each \(\psi_j\) are bijective by the same determinant check as in Section~\ref{sec:four-three}. This gives recovery with \(V\) and each \(Z_j\). On a cross edge the new tail fixes the base of \(U\) and the old tail gives a pair of bases for \(V\). The binary labels of \(\nu\) in each such pair are different, as Appendix~\ref{app:joint} shows. The binary difference determines the base of \(V\). The slope \((2,1)\) of \(\nu\) is independent of each left slope over \(\mathbb F_3\), so the ternary difference determines both digits. This recovers \(S\). Every new forbidden view is contained in \((T,U)\), which is private by the permutation \(\nu\). The two coordinates of \(T\) are independent uniforms of sizes \(36\) and \(12\), giving entropy \(\log432\).

For general odd \(m\), take independent products with one construction for each maximal prime-power factor \(w\) of \(m\). Let \(K=\mathbb F_{w^2}\) and \(K_0=\mathbb F_w\). In \eqref{eq:masks} use \(G=J=K\), four masks \(\alpha_iU\) and four masks \(\beta_jV\), and for all partitions use the quotient onto \(K/K_0\). Choose four distinct nonzero coefficients on each side, with no line \(\alpha_iK_0\) equal to any \(\beta_jK_0\). If \(w=3\), the plane has four lines with two nonzero elements each, so reserve two lines per side. If \(w\ge5\), one line on each side suffices. Each mask and same-side difference is invertible. For each cross cell the two translated lines have independent directions after scaling, so their difference map is bijective.

Restrict each auxiliary factor to four left and three right rows. Products preserve all the tests of Proposition~\ref{prop:additive}. The projection onto the original binary quotient gives the sign conditions of Theorem~\ref{thm:extension} on product cells, and \(6m\equiv2\pmod4\). Thus the obstruction survives even for a new share whose randomness couples different factors. The upper bound follows by adjoining the explicit \(\nu\) share and the fourth right share in each auxiliary factor. Entropies add, giving \(\log(2t^3)\). Deletion and interchange of sides prove both assertions at the same graph parameters. \end{proof}

The original four-by-three law also has no optimal extension to four-by-four, by the same proof. This leaves the possibility of an unrelated four-by-four law. The result identifies a failure of extension of given compatible data, even though local arrays are plentiful and the three-by-four target admits a fresh optimal realization.

\begin{corollary}[The prescribed order-$36$ law]\label{cor:extension36}
For the four-left, three-right law of Theorem~\ref{thm:four-three}, every perfect extension by a discrete fourth right representative satisfies
\[
 \Pr(T=\tau)\le\frac5{1296},\qquad
 H(T)\ge\log216+\log(6/5)+\frac{\log5}{1296}.
\]
At least $260$ positive symbols are necessary. There is a perfect extension with $432$ equiprobable symbols and entropy $\log432$.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:odd-separation} establishes the lower bound before deleting a left representative, and its explicit larger-entropy extension also retains all four left representatives.
\end{proof}

\section{Forced rational mixtures and threshold sharpness}\label{sec:forced}
A rational polytope may have many vertices and none feasible. We now force this phenomenon with the actual decoder tables of the four-vertex path. The construction also distinguishes the denominator of a mixture from that of a row law.

\subsection{A table with two sectors}\label{sec:sectors}\label{a-table-with-two-sectors}

Let \(t\ge3\), \(q=t^2\), \(M=t^3\). Write the path in order as \(A,X,Z,B\). The secret \(S=(s_0,s_1)\) is uniform on \(\mathbb Z_t^2\). For sectors \(e=0,1\) choose positive integers \(l_e<h_e\) with \(l_e\mid h_e\) and \(h_0+h_1\le t^2\). On each side of each sector select a nonempty proper subset of \(\mathbb Z_t\) as the high positions. The multiplicity \(n_A(e,a)\) at a high position is \(h_e\), and elsewhere it is \(l_e\). Use the same rule for \(n_B(e,b)\) with its own chosen subset.

The witness symbols are \(A=(e,a,j,u)\) and \(B=(e,b,k,v)\) with \(a,b,u,v\in\mathbb Z_t\), \(0\le j<n_A(e,a)\), \(0\le k<n_B(e,b)\). Choose distinct functions \(d_{e,j}:\mathbb Z_t\to\mathbb Z_t\) vanishing at zero. For example, store the two base-\(t\) digits of \(j+eh_0\) at positions 1 and 2 and zero elsewhere. Put \[
 f_A(b)=u+d_{e,j}(b),\qquad g_B(a)=v+d_{e,k}(a),\quad
 F=f_A(b),\quad G=g_B(a).
\] Allow only rows with equal sector, subject to one rule according to the two multiplicities, here abbreviated \(n_A,n_B\). \[
\begin{array}{ll}
 n_A=n_B: & k=j+\mathbf1_{\{F=G=0\}}\pmod {n_A},\\
 n_A>n_B: & k=j\bmod n_B,\\
 n_A<n_B: & j=k\bmod n_A .
\end{array}
\] The two core labels are \[
 X=(s_0+a,s_1+F,b),\qquad Z=(s_0+G,s_1+b,a).
\]

\begin{lemma}
\label{lem:sectors}
This table passes the three tests. Its line polytope is a segment with exactly the laws

\begin{equation}
p_{AB}=\frac{\lambda_e}{q^2\max(n_A,n_B)},\qquad
 \lambda_0=\lambda,\quad \lambda_1=1-\lambda,\quad 0\le\lambda\le1 .
 \label{eq:sector-weights}
\end{equation}

A witness symbol of multiplicity \(n\) in sector \(e\) has mass \(\lambda_e/(qn)\).
\end{lemma}

\begin{proof} The two decoders send \((x,y,z)\) respectively to \((x-a,y-f_A(z))\) and \((x-g_B(z),y-b)\). They are bijective in \(x,y\) at fixed \(z\), giving \(t\) preimages of each secret. Their values identify the position and the entire function, whose zero input determines the shift, then the two digits identify the sector and index. The pair \(X,Z\) recovers \(S=(X_1-Z_3,Z_2-X_3)\) in one-based coordinates. Each opposite witness fixes a tail, and varying the secret on a single allowed row fills its entire \(q\)-element slice. Independent sets of the underlying edge have size at most one. These facts give the tests.

Let \(m_A,m_B\) denote masses of particular witness symbols. With \(A\) fixed, every pair \((b,G)\) must have row mass \(m_A/q\) by \eqref{eq:line}. With \(B\) fixed, every pair \((a,F)\) must have mass \(m_B/q\). Fix \(e,a,b,F,G\). For each \(j\) the choice of \(u\) is unique, and likewise \(k\) determines \(v\). Within this block the allowed index pairs form a permutation for equal multiplicities. For unequal ones there is one pair per index on the larger side and \(h_e/l_e\) pairs per index on the smaller side.

For two high positions each edge has mass \(m_A/q=m_B/q\). At a fixed common index \(j=k\), all pairs \((F,G)\) except \((0,0)\) connect the two sets of translates by a complete bipartite graph with one edge removed. This graph is connected. The exceptional pairs join successive indices around a cycle. Every high position on one side meets every high position on the other, so all high witnesses have one marginal mass \(H_e\). In a high-low block every edge has mass \(H_e/q\) and the low endpoint has \(h_e/l_e\) such edges in each relevant cell. Its marginal is \(h_eH_e/l_e\). The low-low blocks then force their edge weights by the permutation condition. The argument also holds in a sector of zero mass.

Summation on one side gives sector mass \(\lambda_e=q h_e H_e\), whence \eqref{eq:sector-weights}. Conversely the same incidence counts show that \eqref{eq:sector-weights} gives each cell its required mass and the sectors total \(\lambda_e\). Both endpoint laws have disjoint nonempty supports. \end{proof}

Conditional on a witness, the opposite representative is uniform on the fixed tail slice for each secret. These observations and the two witnesses together cover every private view. Summing the witness masses over indices and translates makes the tail uniform, so each core label is uniform on \(M\). If \(f_{ie}\) is the fraction of high positions on side \(i\) in sector \(e\), the witness first discloses the sector, then a uniform pair of position and translate, then a uniform index at that position. With \(h(\lambda)\) denoting binary entropy,

\begin{equation}
H_i=\log q+h(\lambda)+\sum_{e=0}^1\lambda_e
      \left(\log l_e+f_{ie}\log(h_e/l_e)\right).                \label{eq:sector-entropy}
\end{equation}

\subsection{A unique midpoint at order 36}\label{sec:midpoint}\label{a-unique-midpoint-at-order-36}

\begin{proposition}\label{prop:midpoint}
The following compatible path table has a unique feasible law, the midpoint of its row-polytope segment. Both witness entropy bounds are tight there, and neither vertex is feasible.
\end{proposition}

Take \(t=6\), \(l_0=l_1=1\) and \(h_0=h_1=9\). Use five high positions in sector 0 and one in sector 1 on side \(A\), with the counts reversed on side \(B\). Equation \eqref{eq:sector-entropy} becomes \[
\begin{aligned}
 H_A&=\log36+h(\lambda)+(1+4\lambda)\log(9)/6,\\
 H_B&=\log36+h(\lambda)+(5-4\lambda)\log(9)/6 .
\end{aligned}
\] Both equal \(\log216\) at \(\lambda=1/2\). At \(\lambda=1\), \(H_A>\log216\) by \(9^5>6^6\). At \(\lambda=0\), the same holds for \(H_B\). Concavity puts each entropy above its chord from the midpoint to its violating endpoint. Hence the midpoint is the unique feasible law.

In each sector there are \(36\) position pairs, of which five are low-low. For each pair there are \(36\) choices of \(F,G\). Thus each sector contributes \(36(31\cdot9+5)=10{,}224\) rows. At the midpoint \(20{,}088\) rows have mass \(1/23{,}328\) and \(360\) rows have mass \(9/23{,}328\). Each witness has \(324\) symbols of mass \(1/648\) and \(36\) of mass \(1/72\). In particular the witness support exceeds the entropy parameter \(216\) and no vertex is feasible.

\subsection{Arbitrary rational weights}\label{arbitrary-rational-weights}

\begin{theorem}
\label{thm:forced-mixture}
For integers \(L\ge2\) and \(1\le m<L\), there is a fixed path table at \(t=4L^2\) whose line polytope is a segment and whose only feasible point has vertex weights \(m/L\) and \(1-m/L\). Both caps are tight there.
\end{theorem}

\begin{proof} Put \(d=4L\), \(t=Ld\), \(m_0=m\), \(m_1=L-m\), \(\alpha=m/L\). In Lemma~\ref{lem:sectors} take \[
 l_e=m_e,\qquad h_e=m_ed^2,\qquad
 f_{A0}=\tfrac12+\frac{m_1}{2L},\quad
 f_{A1}=\tfrac12-\frac{m_0}{2L},\quad f_{Be}=1-f_{Ae}.
\] Each fraction times \(t\) is an integer strictly between \(0\) and \(t\) and \(h_0+h_1=Ld^2\le t^2\). The weighted high fraction on side \(A\) is \((1+\lambda-\alpha)/2\). Substituting into \eqref{eq:sector-entropy} gives, with the Bernoulli relative entropy \(D(\lambda\Vert\alpha)\), \[
\begin{aligned}
 H_A-\log M&=-D(\lambda\Vert\alpha)+(\lambda-\alpha)\log d,\\
 H_B-\log M&=-D(\lambda\Vert\alpha)-(\lambda-\alpha)\log d.
\end{aligned}
\] Both vanish at \(\alpha\). At \(1\) the first excess is \(g(\alpha)\) and at \(0\) the second is \(g(1-\alpha)\), where \(g(x)=\log x+(1-x)\log(4L)\). This function is concave, \(g(1)=0\), and \(g(1/L)>0\) by \(4^{L-1}>L\). Thus \(g>0\) on \([1/L,1)\). The two chords from \(\alpha\) exclude every other point, as in Section~\ref{sec:midpoint}. \end{proof}

At this unique point any row with a high position has mass \(1/(Lq^2d^2)\) and every low-low row has \(d^2\) times that mass. The least common row denominator is \(Lq^2d^2\). Taking \(m=1\) makes the denominator of the mixture itself unbounded as \(L\) varies. These lower bounds concern prescribed data. The same path has simpler laws if a new table is permitted.

The midpoint construction also works for every even $t\ge6$: take $l_0=l_1=1$, $h_0=h_1=n=(t/2)^2$, and high-position counts $t-1,1$ on one side, reversed on the other. At $\lambda=1/2$ both witness entropies equal $\log(t^3)$. The opposite endpoints violate because $n^{t-1}>t^t$, equivalently $(t/4)^{t-2}>4$. This inequality holds at $t=6$ and increases with even $t$. The same chord argument proves uniqueness. Appendix~\ref{app:star} gives the full sharpness statement for $c$ vertices: every $c\ge2$ occurs on a genuine table whose unique feasible point uses all $c$ vertices.

\subsection{The best common witness threshold}
\begin{theorem}\label{thm:threshold}
Let $P$ be a nonempty fixed table polytope with at least one witness, and put
\[
 \Theta=\exp\left(\min_{p\in P}\max_i H(r_i(p))\right).
\]
The following are equivalent: $\Theta$ is algebraic; $\Theta^D$ is positive rational for some positive integer $D$; a rational row law attains the minimum. If these conditions hold, rational minimizers are dense in the optimizer set with the positive rows of each optimizer retained.
\end{theorem}
\begin{proof}
Compactness and continuity give an optimizer. If $\Theta$ is algebraic, apply Theorem~\ref{thm:density} with every cap parameter equal to $\Theta$. Its feasible set is precisely the optimizer set. At a rational optimizer choose an attaining marginal and write it as $N_b/D$. Then
\[
 \Theta^D=\frac{D^D}{\prod_{b:N_b>0}N_b^{N_b}}\in\Q_{>0}.
\]
Conversely $\Theta^D=a\in\Q_{>0}$ makes $\Theta$ algebraic by $X^D-a$.
\end{proof}

\begin{example}[A transcendental optimal threshold]\label{ex:threshold}
In the two-sector path of Lemma~\ref{lem:sectors} take $t=12$, $q=144$, $l_0=l_1=1$, $h_0=16$, $h_1=81$. The condition $h_0+h_1\le t^2$ holds. Use high-position counts eleven and one on the left and reverse them on the right. Write $a=\log16$, $b=\log81$. The excesses of the witness entropies above $\log q$ are
\[
 h(\lambda)+\frac{11\lambda a+(1-\lambda)b}{12},\qquad
 h(\lambda)+\frac{\lambda a+11(1-\lambda)b}{12}.
\]
They cross at $\beta=b/(a+b)=\log3/\log6$, which is irrational by prime factorization. The common excess there is $\eta=h(\beta)+\beta a$. Since $\beta<2/3$, we have $\eta<\log2+2a/3=11a/12$. The right endpoint of the first entropy and the left endpoint of the second have excesses $11a/12$ and $11b/12$, respectively. Concavity on the two chords from $\beta$ proves that their maximum is strictly larger at every other point. Thus the unique minimizing row law has irrational sector mass $\beta$. Theorem~\ref{thm:threshold} shows that $\Theta=q e^\eta$ is transcendental.

Moreover $3^3<2^5$ gives $\beta<5/8$, whence $\eta<(7/2)\log2<\log12$. Thus $\Theta<1728=M$. The original integer cap has rational feasible laws near the minimizer. Only the smaller optimal witness threshold forces irrationality. This genuine table shows why an arbitrary real threshold cannot replace the algebraic-threshold assumption.
\end{example}

\section{Open questions and the scope of the constructions}\label{sec:open}
The universal rationalization theorem resolves the arithmetic replacement question. It does not characterize which compatible tables are feasible, nor does it make local array conditions sufficient for a common law.

\begin{question}\label{q:four-four}
For $q=36$ and $M=216$, does there exist a perfect scheme on two adjacent modules with four parts each and one private witness per module, with uniform secret on $36$ symbols and every share entropy at most $\log216$?
\end{question}
The joint law, witness alphabets, decoders and conditional supports may all be redesigned. This is the unrestricted question. Theorem~\ref{thm:four-three} supplies four left and three right parts, and deletion and transposition give all smaller positive part counts bounded by four except $(4,4)$. The extension theorem excludes an optimal extension of that prescribed law. The paired-projection theorem and the finite appendices exclude their stated families. None of these decides Question~\ref{q:four-four}; the available evidence does not select a justified direction for a conjecture.

For precision, the numerical condition $36>4$ is satisfied. Yeo's prime-power theorem does not apply to $36$. Splitting $t=6$ into $2\cdot3$ produces secret orders $4$ and $9$, and the smaller factor fails the strict $q>4$ condition for four parts. The uniform small-part range $k<2^c$ stops at three for $c=2$. A coordinatewise construction using four mutually orthogonal Latin squares of order six cannot apply, since even a pair of that order is impossible~\cite{St}.

The necessary local array has order $36$, however. An $\operatorname{OA}(36^2,5,36,2)$ exists: on each of $\F_4$ and $\F_9$ take columns $x,y,x+y,x+ay,x+by$, with distinct $a,b\notin\{0,1\}$. Any two columns are invertible coordinates. Their columnwise product gives the required order-$36$ array. The larger difference matrix of Abel, Colbourn and Wojtas~\cite{ACW} supplies eight locally suitable permutation rows. These are local designs, and the cross compatibility of their tails is a further requirement.

\begin{question}\label{q:extension}
What is the minimum entropy, or minimum positive alphabet size, of a perfect added right share when the obstructed old law of Section~\ref{sec:extension} is retained?
\end{question}
For $t=6m$ with positive odd $m$, the entropy excess lies in
\[
 \left[\log\frac{t}{t-1}+\frac{\log(t-1)}{t^4},\ \log2\right].
\]
At $t=6$, at least $260$ symbols are necessary and $432$ suffice by the explicit extension. We do not assert attainment of the lower entropy estimate, the atom bound or the $260$-symbol lower bound by a perfect extension.

A further quantitative question asks for useful bounds on common denominators or on the complexity of finite-table feasibility. The decision proof is exhaustive and the forced-mixture examples prohibit a uniform denominator bound over all prescribed tables without dependence on their data. They leave room for bounds depending on the table and its parameters.

The equality and classification results for forests, substituted trees and cactus graphs are due to Yeo~\cite{YF,YT,YC,YG}. The arithmetic rationalization, witness-incidence criteria and prescribed-law phenomena here use that framework. The distinction between local realizability, one common realization and extension of an existing realization persists after all probabilities have been made rational.

\appendix
\section{Two irrational boundary laws on actual tables}\label{app:irrational}
Use the same four-vertex path with \(t=6\), \(q=36\), \(M=216\) and write \(C=\mathbb Z/6\mathbb Z\). Choose eight distinct functions \(g:C\to C\) vanishing at zero, for example the functions taking independent values in \(\{0,1\}\) at \(1,2,3\) and zero elsewhere. In the second example use seven of them. Both witness alphabets consist of triples \(u=(\theta,w,g)\) and \(v=(\rho,z,h)\), with two coordinates in \(C\) and one function. Take every pair \((u,v)\) as a row. For secret \((A,B)\in C^2\) set \[
 X_1=(\theta-A,\rho,w+B+g(\rho)),\quad
 X_2=(\theta,\rho-B,z+A+h(\theta)).
\] The decoders at \(u,v\) respectively send \((a,b,c)\) to \[
 (\theta-a,c-w-g(b)),\qquad(c-z-h(a),\rho-b).
\] Each has six preimages of each output. Evaluating at the zero argument of the function identifies the shift, then all values identify the function. The decoder tables are distinct. The first two coordinates of both representatives recover \(A,B\) by subtraction.

At fixed \(v\) the first labels fill \(C\times\{\rho\}\times C\) and at fixed \(u\) the second fill \(\{\theta\}\times C\times C\). This verifies both support tests since the underlying tree is an edge. Give the two witnesses independent laws, in each triple drawing the first two components independently and uniformly and the function independently with law \(a\). For any fixed secret, opposite witness and function index, the two free uniform coordinates map bijectively onto the corresponding line slice. This proves \eqref{eq:line} and privacy of both mixed pairs. The two witnesses together are independent of the secret. Each core label is uniform on \(C^3\) and each witness has entropy \(\log36+H(a)\).

\subsection{An irrational algebraic law on a rational slice}\label{an-irrational-algebraic-law-on-a-rational-slice}
\label{ex:algebraic}

Let \(\varphi=(1+\sqrt5)/2\), \(k=(1,-4,-4,-5,0,0,0,0)\) and \(a_j=\varphi^{k_j}/6\). From \(\varphi^2=\varphi+1\) we have \(\varphi^{-4}=5-3\varphi\) and \(\varphi^{-5}=5\varphi-8\). Therefore \[
 \sum_j\varphi^{k_j}=6,\qquad\sum_j k_j\varphi^{k_j}=0 .
\] This gives \(H(a)=\log6\). Both witnesses are tight with \(288\) positive symbols. Their probabilities are \(r_{\theta,w,j}=\varphi^{k_j}/216\). The integer column \(k_j\) and the number \(\log\varphi\) give \eqref{eq:cancellation}. The joint row law has irrational entries since its marginals do.

For an explicit approximation take rational \(8/5<x<5/3\) tending to \(\varphi\) in the vector \[
 (x,5-3x,5-3x,5x-8,1,1,1,1)/6 .
\] Its entries are positive and both stated linear identities for normalization and the weighted exponents hold throughout. Applying \eqref{eq:kl} against the algebraic reference law gives the cap. At \(x=13/8\) the function counts are \((13,1,1,1,8,8,8,8)\) of total \(48\). Taking the product of the two witness laws gives row denominator \((36\cdot48)^2=2{,}985{,}984\).

This explicit product family preserves the displayed marginal equations. To preserve every rational affine identity of the original joint row vector as well, apply Theorem~\ref{thm:density}.

\subsection{Two failed tests with rational approximation}\label{two-failed-tests-with-rational-approximation}
\label{ex:transcendental}

Use seven functions with probabilities \(a(x)=(x,(1-x)/6,\ldots,(1-x)/6)\). Write \[
 f(x)=x\log(6x)+(1-x)\log(1-x),\qquad
 H(a(x))=\log6-f(x).
\] The derivative \(\log(6x/(1-x))\) is positive on \((1/7,1)\). The continuous endpoint values \(f(1/7)=\log(6/7)<0\) and \(f(1)=\log6>0\) give a unique zero \(\alpha\) there. At \(\alpha\) both caps are tight with \(252\) positive symbols per witness.

If \(\alpha=A/B\) in lowest terms, exponentiating the identity gives \[
 (6A)^A(B-A)^{B-A}=B^B.
\] Since \(A\) and \(B-A\) are coprime to \(B\), this implies \(B^B\mid6^A\). A prime divisor of \(B>1\) occurs with exponent at least \(B\) on the left and at most \(A<B\) on the right since \(6\) is square-free. Thus \(\alpha\) is irrational.

Each witness has a group of \(36\) heavy symbols and one of \(216\) light symbols. A rational column of zero weighted average has ordinary group averages \(U,V\in\mathbb Q\) satisfying \(\alpha U+(1-\alpha)V=0\). Irrationality forces \(U=V=0\). Every real combination of such columns has both group averages zero. The logarithms in \eqref{eq:cancellation} are instead constant on the groups, with values \(\log(6\alpha)\) and \(\log(1-\alpha)\). They are distinct, so the representation fails for both witnesses. Theorem~\ref{thm:algebraic} also shows that \(\alpha\) is transcendental. Nevertheless rational \(x>\alpha\) approaching \(\alpha\) give both caps strictly by monotonicity of \(f\). These rational laws stay on the same table with the same support.

\begin{example}[An eighteen-symbol algebraic boundary]\label{ex:eighteen}
For a smaller standalone illustration put $z=(\sqrt5-1)/2$ and take five copies of $z^3/10$, twelve copies of $z^2/10$, and one copy of $z^{-3}/10$. The factorization
\[
 5x^6+12x^5-10x^3+1=(x^2+x-1)^2(5x^2+2x+1)
\]
and its derivative at $z$ give, after division by $z^3$,
\[
 5z^3+12z^2+z^{-3}=10,\qquad
 15z^3+24z^2-3z^{-3}=0.
\]
Thus these positive masses sum to one and their weighted logarithmic exponents cancel. Their entropy is $\log10$, and their boundary tensor vanishes. This example illustrates the arithmetic statement separately from the genuine witness tables above.
\end{example}

\section{Sharpness of the vertex bound for every core size}\label{app:star}
\begin{theorem}
\label{thm:sharp-vertices}
For each \(c\ge3\) there is a compatible table on a star of \(c\) vertices with one representative and one witness at each vertex, at \(t=c^2\), for which the line polytope is a simplex on \(c\) vertices and its barycenter is the only feasible law. Together with Section~\ref{sec:midpoint} this makes the bound of \(c\) vertices sharp for prescribed tables at every \(c\ge2\).
\end{theorem}

\begin{proof}\textit{Construction.} Put \(G=\mathbb Z_t^c\) and \(q=t^c\). The secret \(S\) is uniform on \(G\). Label the center \(0\) and the leaves \(1,\ldots,c-1\). Define \(\pi x=(x_r-x_0)_{r=1}^{c-1}\) and use the all-ones vector \(\mathbf1\) and first unit vector \(\mathbf e_0\). There are sectors \(e\in\mathbb Z/c\mathbb Z\). In a sector the witness at vertex \(i\) is \(Y_i=(e,U_i,j_i)\) with \(U_i\in G\). Two markers on each mask are \[
 a_0=(\pi U_0)_1,\quad b_0=(\pi U_0)_2,\qquad
 a_i=U_{i,i},\quad b_i=U_{i,r(i)}\quad(i>0),
\] where \(r(i)>0\) differs from \(i\). Both markers can vary freely.

In sector \(e\) distinguish vertices \(p=e\) and \(s=e+1\) cyclically, irrespective of tree adjacency. At \(p\) choose \(t-1\) high values of \(a_p\), and at \(s\) one high value of \(a_s\). At these high values use index multiplicity \(n_i=h=c^{c(2c-3)}\), and everywhere else \(n_i=1\). Use \(0\le j_i<n_i\). Allow all same-sector tuples except that when both distinguished positions are high one must have \[
 j_s=j_p+\mathbf1_{\{b_p=b_s=0\}}\pmod h .
\]

For each vertex choose functions \(d_{e,j}:\mathbb Z_t^{c-1}\to\mathbb Z_t\) distinct in the pair \((e,j)\) and vanishing at zero. There are enough since \(ch\le t^{t^{c-1}-1}\), as comparison of exponents in base \(c\) gives \(2c^2-3c+1\le2(c^{2c-2}-1)\). Use labels \[
\begin{aligned}
 X_0&=\big(S+U_0+d_{e,j_0}(a_1,\ldots,a_{c-1})\mathbf1,\ (a_i)_{i>0}\big),\\
 X_i&=\big(S+U_i+d_{e,j_i}(\pi U_0)\mathbf e_0,\ \pi U_0\big)\qquad (i>0).
\end{aligned}
\] Call the mask plus its correction the effective mask. At fixed tail and index each correction is a translation that preserves both markers.

\textbf{Proof of the tests.} A witness subtracts its effective mask at the observed tail. For each of \(t^{c-1}\) tails there is one preimage of each secret. At tail zero the decoder determines the raw mask, then the correction determines the sector and index. On the edge \(0i\), subtract \(a_i\) from coordinate \(i\) of the leaf head to recover \(S_i\). Project the center head by \(\pi\) and subtract the leaf tail to recover \(\pi S\). These determine the entire secret. On a line the tail is fixed and a single row gives every head as \(S\) varies. For a set of leaves the outside witnesses fix the center and therefore all their tails, bounding the tuple count by \(q^{|I|}\). This includes all remaining independent sets needed for test 3.

\textbf{Proof of the simplex assertion.} A line equates the masses of the \(q\) effective-mask cells. An inactive vertex, meaning one outside \(\{p,s\}\), has one index and all masks. Its line has one row per cell, so row weights are independent of that mask. This argument uses only the label of the varying vertex, even if it is the center. Fix the inactive masks and consider the two distinguished vertices. In a high-high block a fixed effective mask on a line determines its two markers, then the varying index by the matching and finally the raw mask. Each edge mass is thus either endpoint marginal in this slice divided by \(q\). At each fixed index the high masks are connected by the unshifted edges, since both sides have high masks with nonzero second marker. The zero-zero edges connect successive indices. Thus one high marginal serves the entire slice. On a high-low block each low marginal is \(h\) times the high one by summing the \(h\) matched choices in a cell. A low-low cell is a singleton.

It follows that the only candidate weights in sector \(e\) of mass \(\lambda_e\) are \[
 p_y=\frac{\lambda_e}{q^c m},\qquad m=\max(n_p,n_s).
\] Indeed each raw mask tuple has exactly \(m\) allowed pairs of indices, and the inactive masks do not change the row weight. Conversely, at a fixed distinguished outside index of multiplicity \(n_{\rm out}\), every effective cell on the other side has \(m/n_{\rm out}\) allowed choices. Its total is \(\lambda_e/(q^c n_{\rm out})\), constant in the cell. This verifies each line. A witness value has mass \(\lambda_e/(q n_i)\). Since sectors are disjoint in each witness coordinate, the sector laws give exactly the \(c\) vertices of the simplex.

\textbf{Mixed private views.} For completeness fix any set \(I\) of leaves and all complementary witnesses at a supported value. The tail \(\pi U_0\) of every selected leaf label is fixed by the complementary center witness. For a prescribed tuple of effective masks, translations preserve both markers. When both distinguished vertices are in \(I\), summing over \(m\) index choices gives \(\lambda_e/q^c\). When exactly one is in \(I\), summing over \(m/n_{\rm out}\) choices gives \(\lambda_e/(q^c n_{\rm out})\). When neither is in \(I\), both distinguished indices and \(m\) are fixed and the weight is \(\lambda_e/(q^c m)\). Each total is independent of the prescribed tuple. The effective masks are conditionally uniform, and translating every head by the same secret preserves that law. For the center with all leaf witnesses the line equation suffices. The all-witness view is private by construction.

\textbf{Proof of uniqueness.} Each witness reveals the sector, its uniform mask and its index, so \[
 H_i=\log q+H(\lambda)
   +\big((1-1/t)\lambda_i+\lambda_{i-1}/t\big)\log h .
\] At the barycenter the excess over \(\log q\) is \(\log c+(\log h)/c=(c-1)\log t\), exactly the permitted amount. Otherwise put \(\delta=\max_i\lambda_i-1/c>0\) and choose a maximizing \(i\). As \(\lambda_{i-1}-1/c\ge-(c-1)\delta\), the linear term increases by at least \((1-c/t)\delta\log h\). Meanwhile \[
 \log c-H(\lambda)\le\log(c\max_i\lambda_i)\le c\delta .
\] For \(c\ge3\), \((1-c/t)\log h=(c-1)(2c-3)\log c>c\). Thus \(H_i>\log M\) and only the barycenter is feasible. \end{proof}

\section{The order-36 masks and partitions}\label{app:joint}
Encode \((a,b,c,d)\in\mathbb F_2^2\times\mathbb F_3^2\) by \(18a+9b+3c+d\). For the input \(u=\alpha+12h\) decode the entry in column \(\alpha\) and add \((0,0,hw_1,hw_2)\) with the row slope \(w\). The final row appears only in the larger-entropy extension.

\[
\begin{array}{c|rrrrrrrrrrrr|c}
 f &0&1&2&3&4&5&6&7&8&9&10&11&w\\ \hline
\phi_0&9&18&35&26&2&33&6&14&28&16&4&19&(1,0)\\
\phi_1&18&35&14&30&20&3&6&12&32&19&17&4&(2,2)\\
\phi_2&9&26&30&32&21&2&10&28&1&3&19&11&(2,0)\\
\phi_3&27&12&21&29&26&5&33&4&14&13&7&19&(1,1)\\
\psi_0&0&1&4&21&30&10&29&13&25&34&16&24&(1,2)\\
\psi_1&27&14&23&0&7&3&26&33&9&32&16&20&(0,2)\\
\psi_2&18&29&11&31&14&22&2&8&4&33&17&24&(0,1)\\
\nu&18&16&15&20&27&21&29&28&12&4&8&0&(2,1)
\end{array}
\]

The first seven rows use the base array credited to R.\ J.\ R.\ Abel by Colbourn and Dinitz~\cite[Sec.~7]{CD}. With zero-based indices the left offsets subtract row $0$ from rows $2,4,5,6$. The right offsets subtract row $1$ from rows $2,3,6$ and then send $(c,d)$ to $(2d,c+2d)$. The displayed slopes specify the expansion fully. All needed permutations and cross checks follow directly from the data below.

The partitions depend only on \(\alpha\).

\[
\begin{array}{c|rrrrrrrrrrrr}
 &0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
P_0&0&0&1&2&3&3&1&4&5&2&5&4\\
P_1&0&1&1&2&3&2&4&3&5&4&0&5\\
P_2&0&1&0&2&2&1&3&3&4&5&5&4\\
Q_0=Q_2&0&1&2&3&4&2&3&1&5&5&0&4\\
Q_1=Q_3&0&1&2&3&1&4&0&5&4&2&3&5
\end{array}
\]

For a row or difference with base entry \((a,b,c,d)\) and slope \(w\), encode the quotient by \[
 3(2a+b)+\big((w_1d-w_2c)\bmod3\big).
\] Write A and B for digits 10 and 11 in this display only. In the first four lines \(f_i=\phi_i\), and in the last four lines \(f_i=\psi_i\) for the indicated subtractions. Each word below gives the twelve digits in base-column order. Each contains every digit once, with all the relevant slopes nonzero.

\[
\begin{array}{c|llll}
 f&f&f-f_0&f-f_1&f-f_2\\ \hline
\phi_0&\mathtt{36B82905A417}\\
\phi_1&\mathtt{695A7124B830}&\mathtt{94836B012A57}\\
\phi_2&\mathtt{379A615B2084}&\mathtt{02137B48956A}&\mathtt{93602157A8B4}\\
\phi_3&\mathtt{958B61A04327}&\mathtt{6B457A938120}&\mathtt{37B021956A48}&\mathtt{6931028B457A}\\
\psi_0&\mathtt{0127A4B56938}\\
\psi_1&\mathtt{9470218B3A56}&\mathtt{9586B437A201}\\
\psi_2&\mathtt{693B58012A47}&\mathtt{6B457A938120}&\mathtt{38BA56794102}\\
\nu&\mathtt{634798AB5120}&\mathtt{65312908AB47}&\mathtt{3297B6401A58}&\mathtt{0725819A4B36}
\end{array}
\]

For instance, the first row has slope \((1,0)\), so the first two entries \(9,18\) give digits \(3,6\), and entry \(35\) gives B. The same formula checks every digit by reduction modulo three.

For the cross cells write a string such as \(12\) for the set \(\{1,2\}\) in the encoding \(2a+b\). The pair in cell \(i,j\) gives all binary differences of \(\phi_i\) between the paired bases of \(P_j\) and all binary differences of \(\psi_j\) between the paired bases of \(Q_i\). Binary subtraction is exclusive-or.

\[
\begin{array}{c|ccc}
 &\psi_0&\psi_1&\psi_2\\ \hline
 \phi_0&(3,1)&(1,2)&(12,3)\\
 \phi_1&(12,3)&(23,1)&(13,2)\\
 \phi_2&(23,1)&(13,2)&(12,3)\\
 \phi_3&(12,3)&(23,1)&(13,2)
\end{array}
\]

Each entry consists of disjoint sets avoiding zero. The ternary slopes on the two sides range over disjoint projective directions, namely the horizontal and diagonal lines on the left and the vertical and opposite diagonal lines on the right. These are the checks in Theorem~\ref{thm:four-three}. The binary digits of \(\nu\) are \(2,1,1,2,3,2,3,3,1,0,0,0\). They differ on each pair in either \(Q\) partition, as used in Theorem~\ref{thm:odd-separation}.

\section{Paired binary projections and a genuine counterexample}\label{app:paired}
Let $m$ be odd and $|A|=|B|=4m$. Suppose $b_1,\ldots,b_4:A\to\F_2^2$ and $c_1,\ldots,c_4:B\to\F_2^2$ are maps such that every individual map and every sum of two maps with distinct indices on the same side takes every value $m$ times. Choose perfect matchings $P_j$ of $A$ and $Q_i$ of $B$. Put
\[
 T_{ij}=\{b_i(a)+b_i(a'):\{a,a'\}\in P_j\},\qquad
 U_{ij}=\{c_j(v)+c_j(v'):\{v,v'\}\in Q_i\}.
\]
\begin{theorem}[Paired projection obstruction]\label{thm:paired}
It is impossible that every $T_{ij},U_{ij}$ avoids zero and $T_{ij}\cap U_{ij}=\varnothing$ for all $i,j$.
\end{theorem}
\begin{proof}
Write $c,d,e=c+d$ for the nonzero binary vectors, called colors. For nonzero $h$ let $x_i^h$ be the bit vector on $A$ whose zero set is $b_i^{-1}(\{0,h\})$. Scalar products are over $\F_2$. These vectors, and $x_i^h+x_k^h$ for $i\ne k$, have weight $2m$. Thus
\begin{equation}\label{eq:paired-inner}
 x_i^h\cdot x_k^h=1\ (i\ne k),\qquad x_i^h\cdot x_i^{h'}=1\ (h\ne h').
\end{equation}
The second equality counts the $m$ occurrences of the unique value where both bits are one. Since $x_i^e=x_i^c+x_i^d$, the numbers $H(i,k)=x_i^c\cdot x_k^d$, $i\ne k$, satisfy
\[
 H(k,i)=1-H(i,k),\qquad x_i^d\cdot x_k^e=x_i^e\cdot x_k^c=H(i,k).
\]
They define a tournament, unchanged by cyclic color permutation and reversed by transposing two colors.

Fix a matching $P$. A row omitting color $h$ has $x_i^h$ changing bit on every pair, since zero is also excluded. Select one endpoint of each pair and let $\sigma(x)$ sum its selected bits modulo two. For two vectors changing bit across every pair,
\begin{equation}\label{eq:paired-phase}
 x\cdot y=\sigma(x)+\sigma(y).
\end{equation}
Indeed a pair contributes $1+x(a)+y(a)$, and there are $2m$ pairs. Three rows cannot omit the same color: their phases would be pairwise distinct in $\F_2$. Thus the four difference types of a matching have total size at least $12-3\cdot2=6$.

For all eight matchings this gives at least $48$, while the sixteen disjoint opposing pairs give at most $16\cdot3=48$. Equality holds everywhere. Every type has size one or two, each matching has two of each size, and each color is omitted twice. The singleton rows cannot share a color: their sum would be constant on each pair, making all its value multiplicities even.

Relabel the rows $A_0,B_0,C_0,D_0$ so their types are $\{c\},\{d\},\{c,e\},\{d,e\}$. The six vectors
\[
 x_{C_0}^d,\ x_{A_0}^d,\ x_{A_0}^e,\ x_{B_0}^e,\ x_{B_0}^c,\ x_{D_0}^c
\]
all change across pairs. Consecutive scalar products equal one, so their phases alternate up to a common complement. Substitution gives
\[
\begin{array}{c|rrrrrr}
(i,k)&A_0B_0&A_0C_0&A_0D_0&B_0C_0&B_0D_0&C_0D_0\\\hline
H(i,k)&0&1&1&0&0&0
\end{array}.
\]
Direct $i\to k$ when $H(i,k)=1$. Outdegrees are $2,1,1,2$. The winner between the degree-two vertices is $A_0$, and the loser between the degree-one vertices is $B_0$. These intrinsic descriptions select the two singleton rows. Reversal exchanges the descriptions and keeps their unordered pair.

The tournament is independent of $P$. All left matchings therefore have the same two singleton rows. Fix one such $i$. Every $T_{ij}$ is singleton, so every $U_{ij}$ is doubleton by equality in the cell bound. These are the four types of the one matching $Q_i$, a contradiction.
\end{proof}

At order $36$, suppose the binary components of all masks on each side are constant on twelve common triples, and each tail pairs triples into six cells. Each binary value and same-side difference has multiplicity three on the twelve bases. Cross bijectivity forces distinct nonzero binary directions on the paired bases. Theorem~\ref{thm:paired} with $m=3$ excludes four masks on both sides, without any affine assumption on their ternary coordinates. With $m=9$ it also applies to arbitrary $36$-input binary projections if the specified common matchings exist. One cannot assume that common compatible matchings refining prescribed tail cells exist in smaller arrays, as the following example shows.

\subsection{Failure of pairing inside prescribed tail cells}
\begin{example}\label{ex:nonpairable}
Put $G=(\F_2^2\times\F_3)\times\F_3$, write points $(a,b,z)$, and encode the two-bit vectors by $0,1,2,3$ with addition $\oplus$. Define $\pi$ by
\[
\begin{array}{c|rrrrrrrrrrrr}
(a,b)&00&01&02&10&11&12&20&21&22&30&31&32\\\hline
\pi(a,b)&00&32&11&31&21&02&12&20&01&10&22&30\\
(a,b)-\pi(a,b)&00&32&11&22&30&10&31&01&21&20&12&02
\end{array}.
\]
Both output rows are permutations. Use $\phi_1=\mathrm{id}$, $\phi_2(a,b,z)=(\pi(a,b),-z)$ and $\psi=\mathrm{id}$. These masks and the left difference are permutations; the last difference coordinate is $2z$.

Let
\[
 P(a,b,z)=\bigl(\lfloor a/2\rfloor\oplus\one_{\{b=1\}},z\bigr).
\]
For $i=1,2$, let $e<f$ be the other two nonzero binary vectors, set $d_0=d_1=e$, $d_2=f$, and define six cells
\[
 Q_i^{-1}(b,\epsilon)=\{(\epsilon i\oplus h d_z,b,z):h\in\F_2,\ z\in\F_3\},
 \qquad (b,\epsilon)\in\F_3\times\F_2.
\]
Since $i,d_z$ form a basis, these are disjoint six-sets covering $G$. The cells of $P$ also have size six.

In a $P$-cell the last coordinate of $\phi_i$ is constant. For each first ternary output the two binary outputs differ by $i$. For $\phi_1$ this is the free lower bit of $a$. For $\phi_2$ the table gives, in first-ternary-output order,
\[
 \{0,2\},\{1,3\},\{0,2\}\quad\text{or}\quad
 \{1,3\},\{0,2\},\{1,3\},
\]
according to the first component of $P$. In a $Q_i$-cell the first ternary coordinate is fixed, and a last coordinate $z$ leaves a binary pair of direction $d_z$. Thus the ternary output of $\phi_i(u)-v$ selects both binary pairs. Their distinct nonzero directions give all four binary differences once. All $72$ cross-cell maps are bijections.

Take $S,U,V$ independent uniform on $G$ and give shares
\[
 X_i=(S+\phi_i(U),Q_i(V)),\qquad Z=(S+V,P(U)).
\]
Proposition~\ref{prop:additive} proves all six recovering edges. The maximal private views
\[
 (U,V),\qquad (X_1,V),\qquad (X_2,V),\qquad (Z,U)
\]
are independent of $S$ by the mask permutations. Core shares are uniform on $216$ labels and witnesses on $36$. The law has $46656$ equal atoms and is optimal.

In a $Q_i$-cell, up to translation, binary multiplicities at $0,e,f,i$ are $3,2,1,0$. A matching avoiding zero must pair all three zero entries with the three other entries, so its type is exactly $\{e,f\}$. Disjointness forces every left pair to have difference $i$ under $\phi_i$, simultaneously for $i=1,2$. But in $P=(0,0)$ the joint binary signatures are
\[
 (0,0),\ (0,1),\ (1,3),\ (1,0),\ (2,2),\ (3,2).
\]
The point $(0,0)$ has no partner of signature $(1,2)$. No common compatible matching refining the prescribed cells exists. This conclusion does not exclude matchings that ignore those cells.
\end{example}

\section{Two finite exclusions with specified construction data}\label{app:finite-data}
This appendix records finite enumerations for two precisely defined families. Their inputs and finite reduction rules are given explicitly. They supplement the analytic paired-projection theorem; neither family covers arbitrary optimal secret-sharing laws.

\begin{samepage}
\subsection{Normalized ACW rows with arbitrary six-element fibers}
Use the encoding of Appendix~\ref{app:joint}. The offsets and slopes of the nine ACW rows $F_i$~\cite[Theorem~2.5]{ACW} are below. At input $\alpha+12h$, add $hw$ to the ternary part.
{\small\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{c|rrrrrrrrrrrr|c}
 i&0&1&2&3&4&5&6&7&8&9&10&11&w\\\hline
0&0&0&0&0&0&0&0&0&0&0&0&0&(0,0)\\
1&0&9&18&27&1&10&19&28&2&11&20&29&(1,0)\\
2&0&32&7&5&15&11&31&13&30&26&19&21&(2,0)\\
3&0&3&21&9&27&24&18&15&33&6&30&12&(0,1)\\
4&0&15&3&30&24&21&9&6&12&27&33&18&(0,2)\\
5&0&12&15&33&29&5&35&20&19&22&7&13&(1,1)\\
6&0&21&28&23&26&7&10&9&35&12&5&34&(2,2)\\
7&0&27&12&25&11&26&8&30&22&16&31&2&(1,2)\\
8&0&18&30&14&34&13&4&24&17&29&26&1&(2,1)
\end{array}
\]}
\end{samepage}
On each side independently, choose a reference row $F_b$ and four other rows, and use masks $F_i-F_b$. There are $9\binom84=630$ choices per side. Allow arbitrary common reindexing of the input on each side, individual output translations, independent common output group automorphisms on the two sides, and arbitrary balanced six-cell partitions for every tail.

\begin{theorem}[Finite enumeration for the normalized ACW family]\label{thm:acw}
No four-left, four-right scheme of the additive form \eqref{eq:masks} occurs in this specified family, even with arbitrary six-element tail fibers.
\end{theorem}

\subsubsection{The spectral reduction}
Identify conjugate nontrivial characters of $G=\F_2^2\times\F_3^2$. There are nineteen classes: three binary characters, four pure ternary pairs and twelve mixed pairs. A character has form $(-1)^{\lambda(b)}\omega^{\ell(z)}$, where $\omega^3=1$, $\omega\ne1$. Its sum on a set is zero precisely when the three signed counts grouped by $\ell(z)$ agree. These are integer tests.

For a six-set $E$ let $\sigma(E)$ be its classes with nonzero sums. Fourier inversion of the difference multiplicity function shows that $E\times F\to G$, $(x,y)\mapsto x-y$, is bijective exactly when $\sigma(E)\cap\sigma(F)=\varnothing$. Indeed each nontrivial Fourier coefficient is the character sum on $E$ times the complex conjugate of the sum on $F$, while the trivial coefficient is $36$.

Let $\mathcal S$ be the finite family of spectra of all six-sets. Define
\[
 D(H)=\bigcup_{K\in\mathcal S:K\cap H=\varnothing}K,
 \qquad C(H)=D(D(H)).
\]
For a union $H$ of members of $\mathcal S$, $H\subseteq C(H)$, $D^3(H)=D(H)$, and $C$ is monotone. If two such unions are disjoint, their closures are disjoint: $C(H)\subseteq D(K)$ and each member of the union $C(K)$ avoids $D(K)$. Call $H$ closed if $C(H)=H$. A nonempty closed spectrum admitting a partner is \emph{small} if it has at most nine classes. Opposing disjoint closed spectra cannot both be large.

For a closed spectrum retain its three counts: total classes, binary classes and pure ternary classes. Allow two count triples to be compatible whenever some disjoint closed spectra have those triples. This relaxes actual compatibility. The count triples are invariant under group automorphisms, since the binary and ternary primary components are characteristic. Translations do not affect zero character sums, and common input reindexing can be absorbed into the tail partitions.

For a four-mask choice $f=(f_1,\ldots,f_4)$ and a partition $\mathcal P$, its profile consists of the four unions
\[
 H_i=\bigcup_{E\in\mathcal P}\sigma(f_i(E)).
\]
Smallness of a coordinate means smallness of $C(H_i)$. A six-set is \emph{concentrated} when its binary multiplicities are three and three on two distinct values. A profile coordinate is concentrated when all six of its image cells are concentrated. Call $H$ \emph{forcing} when every tilable six-set whose spectrum avoids $H$ is concentrated. Only cells whose four images are tilable and profiles with $D(H_i)\ne\varnothing$ can occur in a solution.

\subsubsection{A complete finite enumeration}
The following recursion specifies all the finite checks used here.
\begin{enumerate}
\item Enumerate the $\binom{35}{5}=324632$ six-sets containing zero. Every six-set is a translate of one of these. Record the integer signed-count triples encoding their character sums, their spectra, concentration and tiling partners. Translation recovers all tilable six-sets. Concentration is constant within each tilable spectral class.
\item For each of the $630$ mask choices, take the inverse images, under its masks, of every tilable six-set with small closure or concentrated binary projection. Retain cells for which all four images are tilable. This contains every cell needed in either of the next two recursions.
\item First designate one coordinate as small and restrict to cells small there. Separately designate three coordinates as concentrated and restrict to cells concentrated on all three. Start with every input uncovered and four empty spectral unions. Choose an uncovered point, branch over every permitted cell containing it and contained in the uncovered set, remove that cell and enlarge the unions. Reject when a union has no partner, or when the designated small coordinate becomes large. These are permanent failures under enlargement. At full covers retain distinct union profiles within each fixed four-mask choice.
\item For every all-small profile, and every profile with at least three concentrated coordinates, check that all four unions are forcing. In every retained cell with at least three concentrated images, the multiplicities of its twelve base indices are either $(3,3)$ or $(1,1,2,2)$.
\item Replace coordinates by closure count triples, retaining only profiles with a small coordinate in each final catalog. The separate three-concentrated enumeration supplies the forcing checks in step (iv). Identify catalogs up to a permutation of the four row indices; independent permutations on the two sides are absorbed by relabeling the opposite tail indices. Orient a possible solution so each left profile has a small coordinate: otherwise there would be an all-large profile on both sides, impossible at their intersection. On the right include an all-large wildcard, allowed opposite every small coordinate. Choose four ordered left profiles, with repetitions allowed. For each right tail intersect its possible profile domain with the four corresponding count-triple compatibility conditions. Choose at most two all-small left profiles. The four independent right domains admit a choice with at most two all-small entries exactly when every domain is nonempty and at least two admit an entry that is not all-small. Enumerate all choices passing these tests. The restriction on all-small profiles is justified below.
\end{enumerate}

Every cell required by step (iii) appears in step (ii). Every partition has a unique path if the selected uncovered point is always the least one, so the recursion omits no partition. Requiring all image cells to be tilable is necessary for cross recovery. The partner and smallness rejections are monotone. Count triples and the wildcard enlarge the possibilities and therefore cannot exclude an actual solution incorrectly.

To justify the last restriction, suppose three distinct left tail indices have all-small profiles; their profiles may coincide. Step (iv) forces at least three concentrated coordinates in each right profile, which then forces all four coordinates of each left profile. These left profiles in turn force concentration in every right coordinate. We obtain common matchings within every tail as follows. On each cell every image row takes two binary values three times each. For base multiplicities $(3,3)$ pair across the two bases. For $(1,1,2,2)$ pair the singleton bases together and match the elements of one doubleton base to those of the other. Any division of these weights into two value classes of weight three places one singleton and one doubleton in each class. Thus this same matching separates the binary values in every row.

Every resulting row difference $d$ is nonzero. The binary character with kernel $\{0,d\}$ is constant on the two values, so its sum on that cell is $6$ or $-6$. The color $d$ therefore belongs to its binary spectral support. Opposing spectral supports are disjoint. The common matchings contradict Theorem~\ref{thm:paired} with $m=9$.

The finite integer tests and recursions give the following counts. Counts of profiles and cell occurrences are summed over the $630$ choices before catalog identification.
\begin{center}
\begin{tabular}{lr}\toprule
Quantity&Value\\\midrule
Tilable six-sets containing zero&74,520\\
Nonempty closed spectra with partners&696\\
Closure count-triple types&30\\
Allowed ordered pairs of types&230\\
Normalized four-mask choices&630\\
Catalogs up to row permutation&363\\
Profiles with at least one small coordinate&27,996\\
Profiles with at least three concentrated coordinates&3,708\\
Cell occurrences with at least three concentrated images&21,996\\
Surviving relaxed selections&0\\\bottomrule
\end{tabular}
\end{center}
These are finite enumeration results for the displayed inputs. Steps (i)--(iv) produce the finite catalogs used in step (v); the zero final count proves Theorem~\ref{thm:acw}. No numerical approximation to entropy or to a character sum is used. The conclusion is restricted to the stated normalized matrix family.

\subsection{A specified catalog with masks depending on tail labels}
Let $J=[12]\times\F_3$, and let $S,U,V$ be independent uniforms on $G,J,J$. The model in this subsection is
\[
 X_i=(S+\phi_{i,Q_i(V)}(U),Q_i(V)),\qquad
 Z_j=(S+\psi_{j,P_j(U)}(V),P_j(U)).
\]
The input is $(\alpha,h)\in J$. A binary string $B$, ternary string $D$ and slope $w$ define
\[
 f(\alpha,h)=\left(B_\alpha,
       (\lfloor D_\alpha/3\rfloor,D_\alpha\bmod3)+hw\right).
\]
\[
\begin{array}{c|cc}
\text{role or index}&B&D\\\hline
\text{fixed 1}&\mathtt{000111222333}&\mathtt{507057810120}\\
\text{fixed 2}&\mathtt{000222333111}&\mathtt{408186015270}\\
0&\mathtt{031302102321}&\mathtt{211545560666}\\
1&\mathtt{023301132201}&\mathtt{534063866102}\\
2&\mathtt{013230120312}&\mathtt{173084037038}\\
3&\mathtt{032310321102}&\mathtt{315306604727}\\
4&\mathtt{023310312120}&\mathtt{346002482468}\\
5&\mathtt{012231103230}&\mathtt{266230331378}\\
6&\mathtt{013302201312}&\mathtt{238553067016}\\
7&\mathtt{031302210321}&\mathtt{007686023344}\\
8&\mathtt{032103213102}&\mathtt{183361173256}\\
9&\mathtt{023130132201}&\mathtt{535621572670}\\
10&\mathtt{023310231120}&\mathtt{434012174767}\\
11&\mathtt{012123103230}&\mathtt{667256333101}
\end{array}
\]
The first two roles are fixed, with slopes $(1,0),(-1,0)$. Roles three and four use one of the listed adaptive rows, with slopes $(0,1),(0,-1)$, respectively. On each side the choice for either adaptive role may depend on the edge of its own opposite-witness tail. Every tail pairs the twelve bases and expands each edge over all three values of $h$. The relative binary coordinate change is any permutation $p$ of the three nonzero colors. Common invertible linear changes of ternary coordinates on either side preserve the necessary binary tests.

\begin{theorem}[Finite enumeration for the adaptive catalog]\label{thm:adaptive}
No optimal four-left, four-right additive-head scheme with these roles, mask strings and paired tails exists, even when the two adaptive choices depend on the corresponding opposite-tail labels as specified.
\end{theorem}

For each fixed opposite input, privacy and same-side recovery require all four active masks and their six same-side differences to be bijections, by the necessity argument of Proposition~\ref{prop:additive}. The ordered adaptive pairs satisfying these local requirements are exactly
\[
 (0,8),(0,10),(1,8),(1,11),(2,10),(2,11),
 (3,7),(3,9),(4,6),(5,6).
\]
The ternary strings thus give simultaneous local lifts. The exclusion concerns the cross requirements.

For a binary row $f$ and a matching $M$, let $W_f(M)$ be its six edge differences in the order produced by the least-unused-base recursion below, and $D_f(M)$ their support. A matching is proper for $f$ if zero is absent. Denote the fixed rows by $f_1,f_2$; they satisfy $f_2=\rho f_1$ with $\rho=(1\,2\,3)$, fixing zero. Fixing both tails fixes both selected masks. The collision argument of Proposition~\ref{prop:additive} therefore gives cross-cell bijectivity, so its two binary directions must be nonzero and different.

Here is a complete necessary relaxation using only these finite strings and color sets.
\begin{enumerate}
\item Enumerate matchings proper for $f_1$ by choosing the least unused base and every possible partner of another color. There are
\[
 \sum_{a+b+c=3}\frac{(3!)^4}{(a!b!c!)^2}=3348.
\]
The variables count edges between the three complementary pairs of four color classes, each class having size three.
\item For every ordered pair $P_1,P_2$ retain each of the ten adaptive pairs $(a,b)$ proper on both, such that each of $D_{f_1}(P_k),D_a(P_k),D_b(P_k)$ omits some nonzero color for $k=1,2$. This omission is necessary for the opposing fixed row. Record the two fixed supports and the list of four supports $D_a(P_1),D_a(P_2),D_b(P_1),D_b(P_2)$ for each retained pair. Discard empty lists and identify equal profiles. There are $2825$ profiles.
\item For opposing profiles with matchings $P_1,P_2$ and $Q_1,Q_2$, require
\[
 D_{f_i}(P_j)\cap p(D_{f_j}(Q_i))=\varnothing
 \qquad(i,j\in\{1,2\}).
\]
For each left adaptive pair form all $(r,s)\in\{1,2,3\}^2$ satisfying
\[
\begin{split}
 p(r)&\notin D_a(P_1),\qquad p(\rho(r))\notin D_a(P_2),\\
 p(s)&\notin D_b(P_1),\qquad p(\rho(s))\notin D_b(P_2).
\end{split}
\]
These are the possible first-fixed-row colors of the third and fourth right matching edges incident with one common input vertex. Delete adaptive pairs with no possibilities and let $K_L$ be the union of the remaining possibilities. Define $K_R$ on the other side using $p^{-1}$.
\item Choose all third and fourth left matchings $P_3,P_4$ proper for $f_1$ whose incident color pair belongs to $K_R$ at every left vertex. Retain left adaptive pairs proper on both new matchings as well as the old ones. For the right matchings use $K_L$ and the surviving right adaptive pairs. Taking a union of vertex colors without keeping their association with an individual adaptive pair enlarges the possibilities.
\item For each left adaptive role retain its family of twelve-component vectors $(W_a(P_3),W_a(P_4))$ or $(W_b(P_3),W_b(P_4))$ over surviving pairs, and similarly on the right. In each six-position block, collect every color forced at some position, meaning all vectors of that role family have that color there. Discard opposing families if their forced colors overlap in transposed blocks after $p$. The corresponding two forced edge positions would then conflict at their crossing. Colors may be forced at different positions in a block; each supplies this necessary rejection. The transpose permutation on the four role/matching blocks is $(0,0),(1,2),(2,1),(3,3)$.
\item Index the twelve left choices by the edges of $Q_3,Q_4$, and the twelve right choices by those of $P_3,P_4$, using the fixed edge order within each matching. Allow each left edge independently to choose a vector $L_i$ in its role family, and each right edge a vector $R_j$. An actual edge obtains its active row from either endpoint and hence belongs to that family; dropping the remaining consistency among edge choices enlarges the possibilities. Identify equal ordered pairs of vector families separately for each $p$. The residual necessary system is
\begin{equation}\label{eq:adaptive-residual}
 L_i[j]\ne p(R_j[i])\qquad(1\le i,j\le12).
\end{equation}
If all vectors in one domain agree at a position, delete precisely the conflicting vectors in the opposite domain. Repeat to stability. Reject an empty domain, accept a consistent singleton assignment, and otherwise branch over every vector in a nonsingleton domain.
\end{enumerate}

The last branching is exhaustive on a finite set. Propagation removes only values that conflict with a forced value. Earlier omissions and properness conditions are necessary cross-cell conditions; the unions and independent edge choices only relax actual choices. The paired-matchings recursion exhausts all matchings and profile identification retains exactly the data used subsequently.

Writing permutations in one-line notation $p=(p(1),p(2),p(3))$, for $p=(1,2,3)$ and $(3,2,1)$ there are $4780$ distinct residual systems each. For each of the four other permutations there are $5021$. All $29644$ systems have zero solutions. These finite counts prove Theorem~\ref{thm:adaptive} through the specified relaxation. They exclude no mask string, role arrangement or tail family beyond those stated here.

\section{A second proof through a transcendence-degree deficit}\label{app:deficit}
Let \(P\subset\mathbb R^N\) be a rational polytope, \(r_i\) finitely many rational affine probability marginals and \(M_i\) positive integers. Denote the region \(H(r_i)\le\log M_i\) for all \(i\) in \(P\) by \(E\).

\begin{theorem}
\label{thm:deficit}
If some open set \(U\) in \(\mathbb R^N\) meets \(E\) but contains no rational point of \(E\), there exist positive \(a_1,\ldots,a_n\), drawn from scaled tight marginal entries \(M_i r_i(p)_j\) at a single \(p\in U\cap E\), with rationally independent real logarithms \(\ell_k=\log a_k\) and

\begin{equation}
\operatorname{trdeg}_{\mathbb Q}\mathbb Q(a_1,\ldots,a_n,\ell_1,\ldots,\ell_n)
 \le n-1 .                                                    \label{eq:deficit}
\end{equation}
\end{theorem}

\begin{proof} Among rational affine subspaces meeting \(U\cap E\) minimize dimension \(d\), and use a rational affine parameterization \(p=p_0+Tx\) with \(x\in\mathbb R^d\) at a chosen point. Dimension zero would give a rational point. Minimality implies that \(1,x_1,\ldots,x_d\) are rationally independent. Every active defining inequality of \(P\) holds identically at equality on the subspace, and every zero marginal coordinate vanishes identically there. Otherwise a rational affine hyperplane gives smaller dimension. Thus near \(x\) the parameterization lies in \(U\cap P\), and we may omit the zero entries.

For each tight index \(i\) write \(L_{ij}(X)=r_i(p_0+TX)_j\) for the remaining positive affine forms and \(I\) for the tight index set. Let \(G\) have rows \[
 G_i=\sum_j (\nabla L_{ij})^{\mathsf T}\log(M_iL_{ij}(x)).
\] These are the gradients of the convex functions \(\log M_i-H(r_i)\) in the chosen coordinates, since the entries sum identically to one. If \(Gh\ge0\) for some \(h\ne0\), the supporting hyperplane inequality and continuity of the slack constraints give a short feasible segment in direction \(h\). A varying coordinate on this segment attains a rational value. This contradicts minimality.

It follows by hyperplane separation that zero is in the interior of the convex hull of the rows. In particular \(G\) has rank \(d\), and there is a vector \(u>0\) with \(u^{\mathsf T}G=0\). Indeed a small negative multiple of the average row belongs to the convex hull. Express it as a convex combination and add back that multiple of the average. This also shows that at least \(d+1\) nonzero rows are needed, since zero rows do not affect the cone condition. Every tight algebraic marginal gives a zero row, using Baker's implication in Theorem~\ref{thm:algebraic}. To see this, its rational equations \eqref{eq:cancellation} at \(x\) hold identically on the rational subspace by minimality. Differentiating these affine equations and multiplying by its logarithmic basis gives \(G_i=0\).

Put \(K=\mathbb Q(x_1,\ldots,x_d)\) and \(r=\operatorname{trdeg}_{\mathbb Q}K\). If \(r=0\), every tight marginal is algebraic, so every row of \(G\) vanishes by the preceding paragraph, contradicting \(\operatorname{rank}G=d>0\). Hence \(r>0\). Choose a rational basis \(\ell_1,\ldots,\ell_n\) from all tight logarithms and write \(a_k=\exp\ell_k\in K\). Express each \(\log(M_iL_{ij}(x))\) as \(v_{ij}\cdot\ell\) with \(v_{ij}\in\mathbb Q^n\). Let \(A\) be the matrix over \(K\) with rows \[
 A_i=\sum_j L_{ij}(x)v_{ij}.
\] The tight equations say \(A\ell=0\).

Use a transcendence basis of \(K\) and extend its \(r\) partial derivatives to derivations \(D_1,\ldots,D_r\) of \(K\) as in Theorem~\ref{thm:algebraic}. Define \(B_{kh}=D_hx_k\). The columns of \(B\) are independent over \(K\), since a linear combination of derivations killing all the generators kills the transcendence basis and hence has zero coefficients. A nonzero maximal minor remains nonzero over \(\mathbb R\). Since \(G\) has full column rank, \(GB\) has rank \(r\).

For \(v\in K^{|I|}\) satisfying \(v^{\mathsf T}A=0\), apply \(D_h\) to this equation over \(K\) \textbf{before} multiplying by the real column \(\ell\). The term involving \(D_hv\) vanishes by \(A\ell=0\), giving \[
 0=v^{\mathsf T}(D_h A)\ell=v^{\mathsf T}G B_{\cdot h}.
\] No field derivation has been applied to a logarithm. Row reduction of \(A^{\mathsf T}\) over \(K\) gives a basis of its kernel valid after scalar extension to \(\mathbb R\). Thus the real column space of \(A\) contains that of \(GB\).

Fix one \(D_h\) and put \(W_{D_h}(z)=D_h(D_hz/z)\) and \(w_k=W_{D_h}(a_k)\). The multiplicative identities from the rational vectors \(v_{ij}\) give \(W_{D_h}(M_iL_{ij}(x))=v_{ij}\cdot w\). Hence, abbreviating \(L=L_{ij}(x)\), \[
 (Aw)_i=\sum_j L D_h\left(\frac{D_h L}{L}\right)
       =-\sum_j\frac{(D_h L)^2}{L}\le0 .
\] At least one component is strictly negative, since otherwise column \(h\) of \(GB\) would vanish. Thus \(u^{\mathsf T}Aw<0\) while \(u^{\mathsf T}GB=0\). The column space of \(A\) has dimension at least \(r+1\).

Finally \(A\ell=0\) expresses at least \(r+1\) logarithms as \(K\)-linear combinations of the others. As \(a_k\in K\), \[
 \operatorname{trdeg}_{\mathbb Q}\mathbb Q(a,\ell)
 \le\operatorname{trdeg}_{\mathbb Q} K(\ell)
 \le r+n-\operatorname{rank}A\le n-1 .
\] This proves the unconditional deficit implication. \end{proof}

\subsection{Closing the deficit with the proved discrepancy theorem}
Theorem~\ref{thm:external} contradicts the conclusion of Theorem~\ref{thm:deficit}. Indeed, for rationally independent $\ell_1,\ldots,\ell_n$, choose additive real maps $f_j$ with $f_j(\ell_k)=\delta_{jk}$. The real discrepancy rule supplies derivations $D_j$ satisfying
\[
 D_j\ell_k-\frac{D_ja_k}{a_k}=\delta_{jk},\qquad a_k=e^{\ell_k}.
\]
Their restrictions to $K'=\Q(a_1,\ldots,a_n,\ell_1,\ldots,\ell_n)$, with values in $\R$, are real-linearly independent: apply any linear relation to these $n$ equations. A derivation on a finitely generated characteristic-zero field is determined by its values on a transcendence basis, using the minimal-polynomial extension rule. The space of such derivations into $\R$ has dimension at most $\trdeg_{\Q}K'$. Hence $\trdeg_{\Q}K'\ge n$, contradicting the deficit. This proves density for integer cap parameters by a second route; the replication reduction of Remark~\ref{rem:replication} gives rational parameters. No conjectural premise is used in this completion.

\begin{remark}[The two-cap edge reduction]\label{rem:two-caps}
The earliest obstruction can already be localized when there are two caps. Suppose a rational polytope with two rational affine probability marginals had a feasible point but no rational feasible point. The face reduction in Corollary~\ref{cor:mixture}, with two marginals, would leave an edge, since a feasible vertex is rational. Each forbidden set $H_i>\log M_i$ is a relatively open interval on the edge by concavity. They must cover the two endpoints separately. Their complement is a nonempty closed interval without rational parameters and hence is a singleton $\alpha$ in the open edge. Both caps are tight there. Comparing the concave tangent bound with the corresponding violating endpoint gives opposite nonzero entropy derivatives. If $\alpha$ were algebraic, Theorem~\ref{thm:algebraic} and the one-exception theorem would give rational feasible approximants on the edge. Thus this hypothetical parameter would be transcendental. The deficit argument excludes it as well. This is a reduction within the alternative proof, not an example of a rational-feasibility obstruction.
\end{remark}

\section*{Acknowledgment}
The authors used ChatGPT to assist with this research.

\end{document}